\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Qb}{\overline{\mathbb Q}}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\G}{\mathbb G}
\newcommand{\X}{\mathcal X}

\newcommand{\V}{\mathcal V}
\newcommand{\OO}{\mathcal O}
\newcommand{\Et}{\mathrm{\acute et}}
\newcommand{\crys}{\mathrm{cris}}

\newcommand{\dR}{\mathrm{dR}}

\newcommand{\cl}{\operatorname{cl}}
\newcommand{\Fil}{\operatorname{Fil}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\ol}{\overline}
\newcommand{\one}{\mathbf 1}
\title{Special-fibre cycle classes from local monodromy}
\author{Christopher D. Long}
\date{1 January 2027}
\hypersetup{pdftitle={Special-fibre cycle classes from local monodromy},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
We recover a prescribed cycle class on the special fibre of a smooth projective model from local monodromy on algebraic pairs in characteristic zero. The base is the ring of integers of a finite extension of $\mathbb Q_p$ or the localization of a number field at a finite place. For a smooth middle cycle, one pair gives its class modulo the hyperplane ideal. Two affine slices give a Kummer calculation on an annulus. Auxiliary projective spaces recover the other Lefschetz components. The same construction works at every coefficient prime, including $p$.

Assuming the proposed simultaneous realizations and rational local maps of OpenAI, we obtain the specified classes in those rational map spaces and deduce independence of relations and ranks from the coefficient prime. With a further linear period hypothesis, a class in the required Hodge filtration comes from a rational class of Artin type. Algebraicity requires a separate argument. We explain the overlap with OpenAI's comparison of special maps. For polarized K3 lifts with jointly independent nontorsion Frobenius pairs we give unconditional polynomial generators for the special cycle periods of all mixed products.
\end{abstract}

\section{Introduction}

Let $\X$ be smooth and projective over the ring of integers of a finite extension of $\Q_p$, with generic fibre $X$ and geometric special fibre $X_0$. We also work over the localization of a number field at a finite place. We allow finite extensions of the ground field. All cycles have rational coefficients. A local cohomology class of $X$ will mean a vector in a Weil--Deligne realization. At good reduction we use smooth proper base change away from $p$ and crystalline comparison at $p$. We regard the class of a codimension-$r$ cycle on $X_0$ as a vector in the local realization of $H^{2r}(X)(r)$.

We want to recognize a \emph{specified} such vector using varieties, maps and exact sequences defined in characteristic zero. For instance, the knowledge that the Frobenius invariants have a rational form and that they are spanned over $\Q_\ell$ by cycle classes would not by itself identify this rational form with the one supplied by the cycles.

\subsection{A construction in mixed characteristic}

For a Galois representation $E$ we use the monodromy of its Weil--Deligne representation with its Tate input,
\[
                             N_E:E(1)\longrightarrow E.
\]
Here and below, on applying $N$, the letters for representations denote their local fibres. Normalize $N$ by the relative Kummer pair for $p$ as in Section~\ref{sec:kum}. We use $v(p)=1$. If $E$ is an extension of the unit by $C(1)$ and $N_C=0$, then $N_E$ factors through a vector of $C$. Write $\partial E$ for this vector.

For the class $l$ of a relatively very ample line bundle on a model of pure relative dimension $n=2r$, put
\begin{equation}\label{eq:prim}
               P(X)=H^n(X)(r)\big/lH^{n-2}(X)(r-1).
\end{equation}
Twists in~\eqref{eq:prim} mean that multiplication by the divisor class is a map of weight-zero objects. We write $[c]$ for passage to this quotient.

\begin{theorem}\label{th:main}
Suppose $n=2r>0$, and let $Y\subset X_0$ be a smooth closed subvariety of pure codimension $r$. After a finite extension there are a smooth open $U\subset X\times\A^1$, two disjoint smooth affine locally closed subvarieties $B_1,B_2$ of $U$ on the slices $t=b_1,b_2$, and an extension
\begin{equation}\label{eq:extension}
       0\longrightarrow C(1)\longrightarrow E
                          \longrightarrow \one\longrightarrow0
\end{equation}
obtained by pullback from the relative cohomology
$H^{n+1}(U,B_1\amalg B_2)(r+1)$. There is an injection $j:P(X)\to C$ defined by restriction, and $N_C=0$. With a common choice of signs,
\begin{equation}\label{eq:main}
                \partial E=(v(b_2)-v(b_1))\,j([\cl(Y)]),
                       \qquad v(b_2)>v(b_1)>0 .
\end{equation}
The data are the same at all coefficient primes, including $p$. For a model over a localized number field they can all be taken over a finite extension of that number field.
\end{theorem}

Here $C$ is a quotient of a sum of cohomologies of smooth affine varieties with good compactifications. The construction of $E$ uses a rational residue vector. It does not require a cycle on $X$ lifting $Y$. The $B_i$ are open in their proper slices, and it is important which opens are used. If one just removes from each slice the locus missing in $U$, the degree $n+1$ residue can survive on that slice, obstructing~\eqref{eq:extension}.

\begin{theorem}\label{th:all}
In arbitrary dimension and codimension, a finite collection of rational cycle classes on $X_0$ is obtained, simultaneously at all coefficient primes, by combining the following operations.
\begin{enumerate}
\item use the classes $\partial E$ of Theorem~\ref{th:main} for $X$ times projective spaces,
\item use rational linear maps, cup products, divisor classes and the cohomology of algebraic maps in characteristic zero,
\item take preimages under injective maps formed by these operations and the restriction and quotient maps in the construction.
\end{enumerate}
In these operations one can use kernels, images, cokernels and Tate twists. All the injections used to take preimages, before local realization, are injections of characteristic-zero cohomology objects. No algebraicity of an inverse Lefschetz operator is assumed.
\end{theorem}

Theorems~\ref{th:main} and~\ref{th:all} use no result about the arithmetic tensor curve. Sections~\ref{sec:setup}--\ref{sec:lef} give the proofs. In outline, choose $r$ equations cutting out $Y$ at its generic points and an extra equation $g$ vanishing there. Replace $g$ by $g+t h$. The choice of sections with good reduction is made by letting $t$ approach zero sufficiently slowly relative to the coefficient uniformizer. On an annulus through the sections, $g+th$ has the Kummer coordinate of $t$ on the part over $Y$ and has zero winding on the other part. This reduces the coefficient to the valuation difference in~\eqref{eq:main}.

\paragraph{Which part is geometric?}
There is a formal way to prescribe monodromy if one is allowed rigid motives. In cohomological notation let $z:\one\to A$ be the motivic class over the residue field, with the degree and twist included in $A$. Give $\one\oplus A(1)$ the operator to $\one(-1)\oplus A$ whose only possibly nonzero entry is $z$ from the first to the second summand. It is square-zero. This gives a compact object in the description of good-reduction rigid motives by Binda, Gallauer and Vezzani~\cite[Definition 4.12, Proposition 4.13 and Corollaries 4.14 and 4.33]{bgv}. For normalization compare their Remarks 4.18 and 4.43. Here the residue arrow itself is used as input. In Theorem~\ref{th:main} the extension and the maps defining it are algebraic in characteristic zero. The class used to pull back the extension is the class of a coordinate sphere. The special cycle enters through the choice of the equations. In the other direction, representing monodromy of a given degeneration by correspondences is studied by Consani~\cite[Sections 2 and 6]{consani}.

For a simple example take the product of the elliptic curves $y^2=x^3-x+b$ for $b=1,21$ over $\Q$ polarized by the exterior product of their plane hyperplane bundles. At $5$ their reductions coincide. Apply Theorem~\ref{th:main} to the diagonal there. Its component in the tensor product of the two $H^1$'s survives the quotient and represents the identity after the identification. No characteristic-zero correspondence over $\Qb$ has this specialization. Indeed at $7$ the curves are smooth and have $12$ and $8$ points by enumeration. The Frobenius polynomials are $T^2+4T+7$ and $T^2+7$. Their root valuations at $7$ are respectively $0,1$ and $1/2,1/2$. A correspondence defined over a number field intertwines some common positive powers of these Frobenii on $H^1$ by smooth proper base change away from $7$. Hence it acts by zero there, and likewise at $5$ using a coefficient prime different from both.

For related extension questions over number fields, compare the proposed results of OpenAI on higher Chow degrees for extensions with negative weights~\cite[Theorem 1.1]{xvia} and on realizations of extensions by positive twists of effective homological objects~\cite[Theorem 1.1]{xvib}. The issue here is to construct a pair with a prescribed local monodromy value.

\subsection{Conditional applications}

Put $k=\Qb$ with fixed embeddings into $\C$ and $\C_p$. In the following theorem assume the indicated results from the 31 December 2026 release of the arithmetic tensor curve series. The roles of the separate inputs are specified in Sections~\ref{sec:input} and~\ref{sec:orbit}. The construction above will give rationality in a particular local map space without a period genericity assumption.

\begin{theorem}\label{th:atc}
Let $\X$ be smooth projective over a localization of a number field at a finite place above $p$. Assume the simultaneous realization and rational local map statements \textup{(R)} and \textup{(M)} of Section~\ref{sec:input}, including semisimplicity of the Weil actions.
\begin{enumerate}
\item The rational cycle classes of $X_0$ give rational local maps in the sense of~\cite[Theorem 43.1]{xxix}. Their linear relations and ranks are independent of the coefficient prime, including crystalline cohomology. This applies to products and to ranks of algebraic correspondences between such reductions.
\item Assume also~\cite[Proposition 50.3]{xxix}. For any finite tuple of these classes, the coordinates of its Berthelot--Ogus image in algebraic de Rham bases have transcendence degree over $k$ equal to the dimension of its orbit under the connected group of the global systems, as specified in Theorem~\ref{th:orbit}.
\item For this part add only the finite-place linear period statement~\cite[Lemma 50.1]{xxix} and assume \textup{(M)} at all primes. A rational class of codimension $r$ on $X_0$ whose comparison image belongs to $\Fil^r$ comes from a rational class in characteristic zero fixed by a finite-index subgroup of the Galois group in every realization and of type $(r,r)$ at every complex embedding. The class in characteristic zero is unique, and its comparisons give the specified special class at every prime.
\end{enumerate}
\end{theorem}

The last assertion uses a rational class in the simultaneous category, with a specified Betti vector. Consequently either the rational Hodge conjecture on $X_\C$ or the rational Tate conjecture on $X$ after finite extensions suffices for the class version of the $p$-adic variational Hodge conjecture in this setting. We give the converse with a special-fibre hypothesis. None of these statements identifies a prescribed rational equivalence class to lift.

\paragraph{Overlap with the arithmetic tensor curve.}
OpenAI~\cite[Proposition 53.2 and Theorems 53.7 and 53.9]{xxviii} studies pullbacks on special fibres, maps of rigid motives and evaluations of nearby maps. Already the special-map statement gives another route to the orbit formula and the assertions about relations and ranks. Together with simultaneous realization and finite image in type zero it also gives the filtration consequence. We give the deduction in Section~\ref{sec:previous}. We claim no priority for these consequences under those hypotheses. Our route through monodromy gives the actual local vector under \textup{(R)} and \textup{(M)} alone. It uses only a linear period statement for the filtration argument.

For the period question compare Ancona and Fr\u a\c til\u a~\cite[Proposition 6.10 and Conjecture 8.3]{af} and Baker's works on abelian varieties and K3 surfaces~\cite{bakab,bakk3}. In particular, Baker~\cite[Theorem A(ii)]{bakk3} obtains a dimension formula for K3 readings marked by abelian cycles, under hypotheses on the abelian comparison. His Theorems 4.66 and 4.67 also treat the paired weights and the role of algebraic classes of opposite weights. We compare them with our K3 statements in Sections~\ref{sec:one} and~\ref{sec:lattice}. Desai~\cite[Theorem A]{desai} concerns the complex Betti--de Rham comparison. The group used below is a group of simultaneous realizations. Its identification with a group defined by algebraic correspondences would be an extra assertion. For the independence question compare van Dobben de Bruyn~\cite[Theorem 4.6]{vdb}. Our hypothesis of a smooth projective lifting is significant. The conclusion about independence on this class of varieties alone does not address arbitrary varieties over finite fields.

For products of K3 surfaces, curves and abelian varieties over $\ol{\F}_p$, part (1) implies equality of numerical and homological equivalence for every coefficient prime. The proof in Section~\ref{sec:num} uses the square theorems on the individual factors. It does not give the Tate conjecture on arbitrary products.

\subsection{K3 period algebras}

There is also a result independent of \textup{(R)} and \textup{(M)}. For a list of polarized K3 lifts with jointly independent nontorsion Frobenius pairs on the distinct reductions, one correspondence per reduction and the identifications between lifts suffice to express all special cycle coordinates as polynomials in their entries (Theorem~\ref{th:one}). This applies to the twenty-eight smooth reductions in Corollary~\ref{cor:allrows}, taken one residue characteristic at a time. For dependent spectra Theorem~\ref{th:lattice} gives, under the stated additional assumptions, a field test for Tate that detects even a proper sublattice of finite index. Proposition~\ref{prop:choice} shows that lifts satisfying its group hypothesis can always be chosen. The examples in Sections~\ref{sec:pencil}--\ref{sec:mix} illustrate both the dimension count and disjointness from other period fields.

\section{Equations and sections with good reduction}\label{sec:setup}

Use a discrete valuation ring $R$ as above, with fraction field $F$, uniformizer $\lambda$ and residue field $\kappa$. We work geometrically on the special fibre. Choices over its algebraic closure require only a finite residue extension. Such extensions and totally ramified extensions obtained by adjoining a root of a uniformizer are available in the number field setting as well. Write $l=c_1(\mathcal L)$ for a relatively very ample line bundle. Work on geometrically connected components and use $n=2r>0$. For several components take common powers of the line bundle and a common ramification degree, form the disjoint unions and use the one vector with the chosen residue on each component. On a component disjoint from $Y$ the same construction with empty base locus gives zero in~\eqref{eq:main}.

\begin{lemma}\label{lem:lim}
Let $Y$ be as in Theorem~\ref{th:main}. For $m$ sufficiently large we can choose lifts $f_1,\ldots,f_r,g,h$ of sections of $\mathcal L_0^m$ with the following properties.
\begin{enumerate}
\item On the special fibre $f_1,\ldots,f_r,g$ vanish on $Y$. Outside a closed set of dimension at most $r-1$ the common zeros of the $f_i$ are a disjoint union of the part in $Y$ and a part on which $g$ is invertible. Along the first part the $f_i$ cut out $Y$ smoothly and $h$ is invertible. The second part is smooth.
\item In characteristic zero $V=(f_1=\cdots=f_r=0)$ is smooth of codimension $r$. In $V\times\A^1$ the equation $g+t h=0$ defines a smooth divisor.
\item After adjoining $\pi$ with $\pi^e=\lambda$, for every sufficiently large $e$ we can take
\[
                    b_1=\pi,\qquad b_2=\pi^2
\]
and find two smooth relative hypersurfaces $\mathcal D_i$ of the same positive degree with identical special fibre $D$, containing on their generic fibres
\begin{equation}\label{eq:slices}
                    T_i=V\cap(g+b_i h=0),\qquad i=1,2 .
\end{equation}
No component of $Y$ is contained in $D$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose $f_1,\ldots,f_r,g$ generally in the ideal of $Y$ in degree $m$, and $h$ generally without this condition. These choices separate first jets off $Y$ and generate all conormal fibres along $Y$. Indeed the twisted ideal is globally generated in a fixed degree. Multiplying generators by sections of a sufficiently positive very ample power gives the assertion on jets off the base locus. On $Y$ use the surjection onto the conormal sheaf. In particular Bertini off the base locus works in any characteristic, by counting the conditions of being zero with deficient differential at each point. Along $Y$ the $f_i$ generate the conormal bundle at the generic points. Removing the determinant locus, the zero locus of $h$ on $Y$ and the closure of the part off $Y$ on which the $f_i$ and $g$ vanish gives the first assertion. Each removed set has dimension at most $r-1$.

The matrix of normal differentials of $f_1,\ldots,f_r,g$ on $Y$ has size $r$ by $r+1$. We can and do require that the locus of rank at most $r-a$, for $a\ge1$, has dimension at most
\begin{equation}\label{eq:bad}
                              r-a(a+1).
\end{equation}
This follows by incidence with the determinantal locus, since evaluation is onto the matrix space at each point. A negative bound means the locus is empty.

By Serre vanishing the sections lift. Choose their lifts generally on the generic fibre while retaining the reductions. A coset of the maximal ideal in a finite free module is Zariski dense in its generic fibre. Impose smooth complete intersections for the $f_i$ and also on adding $g,h$ to them, allowing the empty intersection in negative expected dimension. At points of $g+th=0$ with $h\ne0$ the derivative with respect to $t$ is nonzero. At the other points use independence of the differentials of $g$ and $h$ on $V$. This proves the second assertion.

\paragraph{The same limit for both slices.}
In the projective Hilbert scheme of $\X$ take the limit $T_*$ at $t=0$ of the intersections~\eqref{eq:slices} formed with variable $t$ \emph{on the special fibre}. For generic $t$ the expected codimension is $r+1$, including on the components of the $f_i$ locus contained in $Y$, by the first assertion. At the generic point of the special parameter line the equations give a flat family, by the regular sequence criterion for flatness. Thus the rational map from the parameter line over $R$ to the Hilbert scheme is defined there and gives the indicated special family.

For clarity, embed the Hilbert scheme of the common Hilbert polynomial projectively over $R$. Such an embedding exists by the projective Hilbert scheme theorem~\cite{hilb}. Write its generic parameter point in polynomial coordinates $P_j(t)$ over $R$, after clearing denominators, cancelling common factors over $F$ and dividing by a power of $\lambda$ so at least one coefficient is a unit. Their reductions represent the special family at generic $t$ by separatedness. Let $d$ be the smallest index of a power with unit coefficient in some $P_j$. The vector of coefficients of degree $d$, reduced modulo $\lambda$, represents $T_*$. For $t=\pi^i$ and $i=1,2$, divide the coordinates by $\pi^{id}$. If $e>2d$ the terms below degree $d$ vanish upon reduction, and the terms above degree $d$ do too. The same limit is obtained. Each of the finitely many exceptional parameter values of the generic family is avoided by taking $e$ large, since $v(\pi^i)$ tends to zero through positive values. In particular the two flat closures of $T_i$ have the same special fibre $T_*$. This is a statement about schemes.

\paragraph{A smooth divisor through the limit.}
The ideal of $T_*$ contains $f_1,\ldots,f_r,g$ on the special fibre. Its support meets $Y$ in dimension at most $r-1$. Indeed where the $f_i$ cut out $Y$ smoothly and $h$ is a unit, the special family on the punctured parameter line has no points near that part of $Y$. Off $Y$ the $r+1$ displayed sections have independent differentials at their common zeros.

Consider a general section in the ideal of $T_*$ in sufficiently high degree. At a base point its possible differentials span at least the space given by the $r+1$ preceding differentials, since we can multiply each equation by a section nonzero at the point. Off $Y$ the base has dimension at most $r-1$. At base points on $Y$ of rank $r$ the same dimension bound holds. On a stratum of rank $r-a$ with $a\ge1$,~\eqref{eq:bad} gives dimension strictly smaller than $r-a$. On every such stratum the condition of being singular therefore has codimension greater than the dimension of the stratum. Off the base use separation of first jets. This gives a smooth divisor $D$ containing $T_*$ and containing no component of $Y$.

Take the degree $m'$ sufficiently high also for the first cohomology of the twisted ideal of $T_*$ to vanish. For either flat closure the ideal sheaf reduces to this same ideal sheaf by flatness. Multiplication by $\pi$ on its twisted first cohomology is therefore surjective. The module vanishes by properness and Nakayama's lemma. Thus the degree can be chosen using $T_*$ alone. Lift the one equation of $D$ separately in the two ideal sheaves. The resulting divisors are flat and smooth, by smoothness on the special fibre and properness. This proves the third assertion.
\end{proof}

Choose one more section $d_\infty$ of $\mathcal L^m$, with smooth divisor $\mathcal D_\infty$ transverse to both $\mathcal D_i$, such that its reduction $D_\infty$ contains no component of $Y$. Choose on the special fibre first, then lift. This choice may be made over an unramified extension of the original ring, before adjoining $\pi$, since the two special divisors are the same. Smoothness and transversality then follow by properness. In the rest of the construction use
\begin{equation}\label{eq:open}
   L=X\setminus D_{\infty,F},\qquad
   B_i=L\setminus D_{i,F},\qquad B_0=X_0\setminus(D_\infty\cup D),
\end{equation}
where $D_{\infty,F},D_{i,F}$ denote the generic divisors. All these opens are affine. On $L$ and its model regard $f_i,g,h$ as functions by dividing by $d_\infty$. Put
\[
 Z=\{f_1=\cdots=f_r=g+t h=0\}\ \subset L\times\A^1,\qquad
 U=(L\times\A^1)\setminus Z .
\]
The slices $B_i$ as written are open in $U\cap\{t=b_i\}$. In general they need not be closed there. To make them closed after adjoining an affine space, use the following convention.

Choose a closed embedding $B=B_1\amalg B_2\hookrightarrow\A^M$. Its graph together with the two maps to $U$ embeds $B$ as a closed subvariety of $U\times\A^M$. Use this pair for relative cohomology $H^*(U,B)$ throughout. Equivalently take the shifted cone of pullback under the given map $B\to U$. Indeed projection from $U\times\A^M$ induces an isomorphism on cohomology, compatible with the maps to $B$, so the two cones agree under this natural comparison. This convention allows the use of statements about algebraic pairs with closed second member.

\section{The relative class and its weight}\label{sec:kum}

Cohomology in characteristic zero will be taken with its usual rational Betti, algebraic de Rham and $\ell$-adic realizations when the data are over a number field. Only the Galois realizations are needed over a local field. Use geometric cohomology. Local Frobenius means geometric Frobenius. We work over a sufficiently large unramified coefficient field at $p$, and may extend the coefficients algebraically. At the residue characteristic the local realization is Fontaine's potentially semistable functor. Away from it we use the usual Weil--Deligne functor. Both are exact on the representations used below.

For $s_1,s_2\in F^\times$ distinct, the extension from
\begin{equation}\label{eq:kummer}
                      H^1(\G_m,\{s_1,s_2\})(1)
\end{equation}
has quotient $\one$ via the class of the coordinate and subspace $\one(1)$ via first endpoint minus second endpoint. Thus the quotient of the endpoint values by the diagonal maps by $[(a_1,a_2)]\mapsto a_1-a_2$, with $1$ represented by $(1,0)$. Use the same cone convention throughout. Up to a fixed sign this is the Kummer class of $s_2/s_1$. Indeed in relative homology a path with boundary $[s_2]-[s_1]$ gives the cocycle of compatible roots of this ratio by lifting through the power maps. Duality, the identification of the class of the coordinate and the choice of boundary difference can change the sign, in exactly the same way for all pairs.

For each realization divide the monodromy with Tate input by its scalar on this exact sequence with $s_1=1,s_2=p$, using precisely these two identifications. Denote the result by $N$. Then $\partial$ on~\eqref{eq:kummer} is $v(s_2)-v(s_1)$. Away from $p$ this follows from tame inertia, since the roots of units of order prime to $p$ are unramified. At $p$ Kummer classes of units are crystalline, and the uniformizer class is semistable with nonzero monodromy. Equivalently in the semistable period ring the logarithm for $p$ has constant nonzero monodromy and the unit logarithms have zero monodromy~\cite[Lemma 8.3.9 and Examples 9.2.8--9.2.9]{bc}. Additivity and an identity $x^a=p^b u$ with $u$ a unit give the normalization at every finite extension. This convention requires no separate choice between the signs for a path and a cohomology symbol.

\subsection{The sphere class}

Let $P=L\times\A^1$, $n=2r$. On $U$ there is a map
\begin{equation}\label{eq:sphere}
                (f_1,\ldots,f_r,g+t h):U\longrightarrow
                              \A^{r+1}\setminus\{0\}.
\end{equation}
Use the generator of $H^{2r+1}(\A^{r+1}\setminus\{0\})(r+1)$ with residue one at zero in the indicated coordinate order. Denote its pullback by $w$. Equivalently this is the Gysin image of the Kummer class of $g+t h$ on $(V\times\A^1)\cap U$, where we restrict $V$ to $L$ here and below. To see this description, use the punctured last axis in the target. The Gysin of its unit coordinate has residue one by transitivity of the fundamental classes of the successive coordinate loci. The pullback is transverse along the first $r$ equations, so the same formula holds on $U$. The normalization can also be read off from the product of the coordinate symbols on the cover of the punctured affine space by the principal opens. We use the same orientation for the sphere and the Gysin map.

By purity for the smooth centre $Z$ of codimension $r+1$ and affine vanishing for $L$, restriction and residue give
\[
         H^n(L)\simeq H^n(U),\qquad
         H^{n+1}(U)(r+1)\simeq H^0(Z).
\]
Indeed $H^{n+1}(P)=H^{n+2}(P)=0$. The vector $w$ has residue one along every component. The long exact sequence of $(U,B)$ and $H^{n+1}(B)=0$ give an extension of $H^0(Z)$ by $C(1)$ with
\begin{equation}\label{eq:C}
 C=\operatorname{coker}\left(
       H^n(L)(r)\longrightarrow H^n(B_1)(r)\oplus H^n(B_2)(r)
                           \right).
\end{equation}
Pull back along $\one\to H^{n+1}(U)(r+1)$ given by $w$ to obtain~\eqref{eq:extension}. All operations, in particular this last map induced by~\eqref{eq:sphere}, are on characteristic-zero realizations. The localization and vanishing statements are the usual purity, comparison and affine Lefschetz theorems~\cite[Theorem 15.1 and Corollary 16.2]{milne},~\cite{deliii,bei}.

\begin{lemma}\label{lem:weight}
The local realizations of $C$ have zero monodromy. They have weights at least zero, and the weight-zero subspace is canonically $j(P(X))$. The map $j$ is induced by putting a representative on one slice with the sign fixed by~\eqref{eq:kummer} and zero on the other. In particular $\partial E$ belongs to this subspace.
\end{lemma}
\begin{proof}
First compute weights on the generic fibre. All proper strata of the two compactifications in~\eqref{eq:open} are smooth projective with good reduction. Their degree-$i$ cohomologies have weight $i$ by the Weil conjectures and crystalline comparison of characteristic polynomials~\cite{weil,km}. In the following calculations one can use the sums of generalized Frobenius eigenspaces with the indicated absolute values.

For one smooth boundary divisor the bottom weight in untwisted degree $n$ is the image of $H^n(X)$. The next term in the Gysin sequence embeds into $H^{n-1}$ of the divisor twisted by $-1$, of weight $n+1$. The kernel on $H^n(X)$ is $lH^{n-2}(X)$ by weak Lefschetz on the divisor and the projection formula. All boundary degrees are positive. For two divisors first remove the first and then the remaining open part of the second. In degree $n-2$ on this open divisor the image from the proper divisor has weight $n-2$, with quotient of weight $n-1$, again by Gysin. After twist by $-1$ the latter cannot contribute a new relation in weight $n$. The former adds only multiples of $l$. The new terms from degree $n-1$ on the open divisor twisted by $-1$ have weights $n+1,n+2$. These arguments work also for $n=2$, with groups in negative degrees taken to be zero.

It follows that in~\eqref{eq:C} the map on bottom weights is the diagonal on $P(X)$. Restriction from $X$ on the first slice and zero on the second thus gives the indicated injection, already on the original cohomology by faithful comparison. The weights of $C$ are in $[0,2]$ and its weight-zero part is $j(P(X))$.

We explain why this calculation suffices even without comparing the full cohomologies of the open complements. Write $\mathcal H$ for geometric \'etale cohomology on the special fibre away from $p$ and rigid cohomology there at $p$, extending scalars as needed. Use the natural restriction maps for smooth models recalled in Section~\ref{sec:comparison}. Taking their difference on $B_0$ kills the image of $H^n(L)(r)$ by functoriality, and gives
\begin{equation}\label{eq:diff}
                  d:C\longrightarrow\mathcal H^n(B_0)(r).
\end{equation}
On $j(P(X))$ this is just restriction of the proper comparison to $B_0$. It is injective there. Indeed the same two Gysin sequences on the special fibre give kernel $lH^{n-2}$ from the proper variety. Weak Lefschetz on the proper strata follows also from their liftings, with the divisor maps compatible under smooth proper comparison.

Now $N_C:C(1)\to C$ has image in weight zero by the weight range. The target of~\eqref{eq:diff} has zero monodromy, so $d N_C=0$. Injectivity on weight zero gives $N_C=0$. Finally $\partial E$ is Weil invariant by equivariance with the Tate input, so is of weight zero.
\end{proof}

For any further open $B^o\subset B_0$ whose complement has codimension at least $r+1$, the injection on $j(P(X))$ stays injective on restriction to $B^o$. Indeed cohomology with support in this complement vanishes through degree $2r+1$ by purity, using a smooth stratification. In particular the restriction in degree $n$ is an isomorphism.

\section{Comparison on an annulus}\label{sec:comparison}

Let $S$ be a smooth quasi-projective scheme over the current valuation ring $R$, with geometric special fibre $S_0$. Write
\[
                  \mathcal A=\Spec R[u,z]/(uz-\pi),
                  \qquad s_1=1,\quad s_2=\pi
\]
where $\pi$ is the current uniformizer and the two sections are indexed by their $u$-values. Thus the generic curve has coordinate $u$ on $\G_m$. The second coordinate $z$ here is unrelated to the locus $Z$ of Section~\ref{sec:setup}. At $p$ use the closed annulus with its overconvergent structure.

\subsection{Restrictions on smooth spaces}

Away from $p$ restriction near the special fibre is the natural map from geometric generic cohomology to the cohomology of the geometric special fibre with coefficients in nearby cycles. One may first restrict to an open model containing the whole special fibre in question. This operation is Galois equivariant. For a smooth model the target is $\mathcal H(S_0)$. For a proper smooth model the map is smooth proper base change.

At $p$ take the following maps on \emph{absolute} cohomology.
\begin{enumerate}
\item Use Beilinson's comparison~\cite[Sections 2.5 and 3.2--3.4]{bei} for the potentially semistable realization of a smooth algebraic variety, with its monodromy and Tate normalization. Pass from algebraic to analytic Hyodo--Kato cohomology by Shao's GAGA comparison~\cite[Theorems 5.2 and 5.3]{shao}, compatible with monodromy, Frobenius and the de Rham comparisons.
\item Pass to geometric cohomology over the completed algebraic closure and extend the unramified coefficient field to its completion. The analytification is partially proper and has its canonical dagger structure~\cite[Example 1.8(b) and Theorem 2.3]{gk}. On this source invert the natural map from overconvergent to rigid analytic Hyodo--Kato cohomology, compatibly with Frobenius, monodromy and de Rham comparison~\cite[Lemma 4.30 and Corollary 4.32]{cn}. Then restrict in the dagger category to the generic fibre of the weak completion, called the tube below. We keep the overconvergent theory there, in particular on closed annuli.
\item We use the realization of rigid analytic motives in Binda, Kato and Vezzani~\cite[Definitions 2.27, 3.3, 3.6, 3.9, Proposition 3.8 and Remarks 3.4, 3.10--3.12]{bkv}. It agrees with overconvergent Hyodo--Kato theory and is monoidal on compact motives. Smooth quasi-compact separated spaces give compact motives here with rational coefficients~\cite[Corollary 2.4.13, Definition 2.4.14 and Proposition 2.4.22]{agv},~\cite[proof of Proposition 4.1]{bkv}. See the correction~\cite{agve} to Lemma 2.1.4 of~\cite{agv}, whose added conditions hold in the applications there. This applies to our tubes of smooth finite-type separated models. For other spaces the requisite compactness is checked below. For the completed coefficient convention see~\cite[(4.1), (4.16), Lemmas 4.17--4.18 and Proposition 4.24]{cn}. On compact motives the realizations are finite dimensional by dualizability. On an increasing quasi-compact exhaustion the cohomology groups at the finite stages satisfy Mittag--Leffler by finite dimensionality. Their stable images are quotients of the inverse limit and hence have bounded dimension when the limit is finite dimensional. They are then eventually isomorphic. Thus in the products used below passage to the completed coefficient field gives ordinary scalar extension on cohomology. All restrictions respect monodromy.
\item On a smooth weak formal model use the resulting overconvergent Hyodo--Kato group, with zero monodromy by the smooth model calculation~\cite[Corollary 3.37 and Proposition 4.10]{ey}. We keep the group with its operators before extending to $\C_p$. For the difference, support and endpoint calculations over $\C_p$, use the natural de Rham comparison of~\cite[Theorem 4.27]{cn} followed by identification of dagger de Rham cohomology with rigid cohomology of $S_0$ by rigid base change~\cite[Definition 2.3 and Propositions 2.5, 2.8]{ey}. This is the meaning of $\mathcal H(S_0)$ at $p$ in these calculations. Use it also on opens of $S$. The required agreement with the original proper comparison on classes restricted from a smooth proper model follows by naturality and Berthelot--Ogus compatibility on the proper model~\cite[Proposition 6.13, diagram (6.7)]{ey},~\cite[Lemma 2.5 and Theorem 1.2]{niz}. Faithful extension detects injectivity and the resulting equalities. For the good-reduction identification via the Frobenius-equivariant section over the divided-power envelope compare also the proof of~\cite[Proposition 11.5]{iik}. No identification between separately constructed de Rham comparison arrows on arbitrary nonproper models is required.
\end{enumerate}

For clarity, the comparison with forms here preserves exterior products. In the local construction of~\cite[Lemma 2.6 and Theorem 2.12]{cn}, write $s$ for the Frobenius section of the projection from the crystalline complex to the Hyodo--Kato complex $H$. On the derived completed tensor square of $H$, Frobenius is still invertible up to isogeny. Multiplication followed by $s$ and the product of two copies of $s$ give the same map after projection. The vanishing of the derived Frobenius-equivariant Hom into the fibre in that lemma gives equality before projection. The pullbacks and changes of base in~\cite[(2.27)]{cn} preserve products. So do specialization and descent in~\cite[Corollary 2.31, (4.4), (4.25) and Theorem 4.27]{cn}. Applying this to the two projections gives the exterior product assertion.

The preceding assertions on smooth models give the maps used in~\eqref{eq:diff}. We next treat the monodromy on a relative group. Its value is additional information beyond the two absolute groups.

\subsection{The pair used in restriction}

Let $W$ be an open in $S_F\times\G_m$ containing $S_F\times\{1,\pi\}$ and obtained by removing a closed locus whose closure in $S\times\mathcal A$ misses the special fibre. Denote the marked subvariety by $J=S_F\times\{1,\pi\}$. We allow $W$ to be the entire product.

\begin{lemma}\label{lem:annulus}
There is a map of local realizations, compatible with monodromy, from $H^{n+1}(W,J)$ to
\begin{equation}\label{eq:localpair}
           \mathcal H^n(S_0)\otimes H^1(\G_m,\{1,\pi\}).
\end{equation}
On the quotient of the right hand side by the endpoint subspace this map is obtained by forgetting the sections, restricting near the special fibre and taking the $H^1(\G_m)$ component. On a pair of boundary classes from $H^n(S_F)$ it is their restricted difference. Relative monodromy in~\eqref{eq:localpair}, with the twists of~\eqref{eq:extension}, is multiplication by $v(\pi)$ from quotient to boundary.
\end{lemma}

\begin{proof}[Proof away from $p$]
The stalk calculation for a strict normal crossing gives $R^0\Psi=\Q_\ell$ on the two affine lines forming the special fibre of $\mathcal A$, and $R^1\Psi=\Q_\ell(-1)$ at their intersection, with no other terms. The symbol of $u$ gives the generator there. Indeed the two branch symbols are taken modulo their sum~\cite[Proposition 1.1.2]{saito}. The union of the two affine lines has no higher ordinary cohomology, by normalization and the exact sequence at the intersection. Hence restriction from $\G_m$ on the generic fibre is an isomorphism in degrees zero and one and thus in all degrees. This remains so for the pair by naturality on the marked sections.

Smooth base change for nearby cycles gives the pullback of this same complex on the product with $S_0$. Restrict to the open model of $W$ containing the whole special fibre. Apply K\"unneth to the product and its sections, taking the shifted cone of the two evaluations. This gives~\eqref{eq:localpair}, since relative cohomology of the second factor is concentrated in degree one. The first factor is unramified. The monodromy calculation is~\eqref{eq:kummer}.
\end{proof}

\subsection{Realizing the relative group on a smooth variety}

For the proof at $p$ we first give an algebraic observation. For a Cartier divisor the same construction with equation $yv=s$ and projection off evaluation at $y=1$ occurs in the proof of~\cite[Lemma 53.6]{xxviii}. We include the argument for a smooth centre, keeping track of the restriction and the boundary needed on the annulus. If $J\hookrightarrow W$ is a smooth closed subvariety of a smooth variety, write
\[
  D(W,J)=\operatorname{Bl}_{J\times0}(W\times\A^1_y)
                      \setminus\widetilde{W\times0}.
\]
This is the deformation to the normal bundle. It is smooth, with open part $W\times\G_{m,y}$, closed fibre the normal bundle $N_{J/W}$ and a closed subvariety $E_J=J\times\A^1_y$ meeting that bundle along its zero section. For these facts one can use the local coordinates $x_i/y$ for parameters $x_i$ normal to $J$, or~\cite[Chapter 5]{fulton}. For brevity write $D'=D(W,J)$.

\begin{lemma}\label{lem:def}
With the stated Tate twist there is a natural isomorphism
\begin{equation}\label{eq:def}
 H^i(W,J)\simeq
 \ker\big(H^{i+1}(D')(1)\xrightarrow{y=1}H^{i+1}(W)(1)\big).
\end{equation}
On $y\ne0$ the corresponding absolute class is the product of the absolute image on $W$ with $[y]$ on the right.
\end{lemma}
\begin{proof}
Restriction gives an isomorphism
\[
 H^*(D',E_J)\longrightarrow
 H^*(W\times\G_{m,y},J\times\G_{m,y}).
\]
In fact the map on the two support terms for $y=0$ is, by transverse purity, restriction from the normal bundle to its zero section, an isomorphism. Apply the two localization triangles. Split at $y=1$. The kernel on the right is the product with $[y]$ by relative K\"unneth. On the left the map from relative to absolute cohomology induces an isomorphism on these kernels. Indeed in the restriction of the long exact sequence of $(D',E_J)$ to $(W,J)$ there is a section given by projection, and the kernel for $E_J$ is zero by homotopy invariance. These identifications give~\eqref{eq:def}. They are natural for morphisms of pairs, since the deformation space, described by adjoining the ideal divided by $y$, is functorial and the isomorphism uses restriction and projection. The purity argument serves only to show invertibility.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:annulus} at $p$]
Write $S^\dagger$ for the smooth tube and $A$ for the overconvergent annulus $|\pi|\le |u|\le1$. Put
\[
 T=D(\G_m,\{1,\pi\})=\{yv=(u-1)(u-\pi),\ u\ne0\},\qquad
 T_A=T^{\rm an}|_A .
\]
The deformation space for $(W,J)$ is the inverse image of $W$ in $S_F\times T$. Its analytification contains $S^\dagger\times T_A$ by the hypothesis on $W$.

Restriction from $T^{\rm an}$ to $T_A$ is an isomorphism on Hyodo--Kato cohomology. First consider restriction from $\G_m$ to $A$. It is an isomorphism as can be seen after de Rham comparison~\cite[Proposition 3.11 and Theorem 5.3]{shao},~\cite[Theorem 2.3]{gk}. Overconvergent Laurent series give cohomology generated by $1$ in degree zero and $du/u$ in degree one. Termwise integration of a form of zero residue is possible on a slightly smaller strict neighbourhood, since division by the nonzero integer exponents costs at most a polynomial in their size.

Here is the product justification for the unbounded deformation coordinates. First $\G_m^{\rm an}$ has compact motive. Cover the analytic projective line by the two affine charts, a cover refined by their closed unit discs. Each affine line contracts by scaling with the closed unit ball, and the projective line has compact motive by quasi-compactness. The intersection therefore has compact motive by Mayer--Vietoris. The same homotopy argument on unbounded spaces can be read on increasing unions of closed balls.

Use on $T^{\rm an}$ and $T_A$ the open $y\ne0$ and the inverse images of the two disjoint closed discs of radius $\rho=|\pi|^2$ about $1,\pi$. Both discs lie in $A$. These covers are admissible. In fact the simultaneous inequalities $|u-1|,|u-\pi|\ge\rho$ give the remaining domain of a refinement, and imply $y\ne0$. Over the disc about $a$, with $b$ the other centre, the coordinates $y$ and $v'=v/(u-b)$ identify its inverse image with
\[
        \{(y,v')\in(\A^2)^{\rm an}: |yv'|\le\rho\},
                    \qquad u=a+yv'.
\]
This space contracts by $(y,v')\mapsto(sy,sv')$ for $|s|\le1$, giving the unit motive by ball homotopy invariance~\cite[Definition 2.1.11]{agv}. Its intersection with $y\ne0$ is the disc times $\G_{m,y}^{\rm an}$. The whole open $y\ne0$ is the respective base times $\G_{m,y}^{\rm an}$. The pieces and intersections thus have compact motives. Mayer--Vietoris gives the same for both deformation spaces.

On the disc charts and their intersections with $y\ne0$ restriction is the identity. On $y\ne0$ use the annulus calculation times the identity on the other factor. Mayer--Vietoris proves the claimed restriction isomorphism, also after taking the product with $S^\dagger$. In particular no bound on $y$ or $v$ has been imposed.

Apply~\eqref{eq:def} on $(W,J)$ and restrict on absolute cohomology to $S^\dagger\times T_A$. This preserves the kernel at $y=1$. On the second factor this kernel, after the twist by one, is precisely $H^1(\G_m,\{1,\pi\})$ in degree two and zero in other degrees, by the restriction isomorphisms for $T$ and $\G_m$ and~\eqref{eq:def} on the algebraic curve. This gives~\eqref{eq:localpair}, compatibly with monodromy. The quotient assertion follows by restricting further to $y\ne0$ and reading the coefficient of $[y]$.

For the boundary assertion first take $W=S_F\times\G_m$. The construction is exterior product of restriction on $S_F$ with the identity on the relative cohomology of the algebraic curve, by the product descriptions in the proof of~\eqref{eq:def}. Since $n$ is even there is no sign in moving past the first factor. For general $W$ the inclusion into this product is the identity on the two marked sections. Its deformation map is the open inclusion just used, so naturality on algebraic pairs proves the boundary assertion. Finally the first factor in~\eqref{eq:localpair} has zero monodromy. Use~\eqref{eq:kummer} on the second.
\end{proof}

\subsection{The coefficient of the annulus}

Shrink $B_0$ to $B^o$ by removing the closed set in Lemma~\ref{lem:lim}(1). It has codimension at least $r+1$ in $X_0$. Write $Y^o=Y\cap B^o$. Choose a smooth model $S$ of this open by removing from $\X$ both lifted boundary divisors $\mathcal D_i$, the divisor $\mathcal D_\infty$, and the indicated closed subset of the special fibre. Its generic fibre maps to both $B_i$. The special zero scheme of the $f_i$ in $S_0$ is a disjoint union
\[
                            Y^o\amalg W^o .
\]
Here $h$ is a unit on $Y^o$ and $g$ is a unit on $W^o$. Both are smooth, and the equations $f_i$ are transverse there. Write $\V$ for their relative zero scheme on $S$. We only need its smooth part near the special fibre.

In a neighbourhood of $Y^o$ on $\V$, $g$ is divisible by the \emph{old} uniformizer $\lambda$, before adjoining $\pi$. To see this, use any trivialization on the original model near a point where the $f_i$ cut out $Y$ smoothly. Modulo $\lambda$ the restriction of $g$ to that zero scheme vanishes. These properties hold on the original model, before making either of the deletions using $\mathcal D_i$. After the base change and division by the local unit representing $d_\infty$, write $g=\pi^e g_1$ locally on $\V$ there. This higher order of divisibility is the reason for making the choices in that order.

Put $J=S_F\times\{1,\pi\}$ and let $W$ be the open in $S_F\times\G_m$ obtained by removing
\[
              f_1=\dots=f_r=F_u=0,\qquad F_u=g+\pi u h .
\]
Both sections lie in $W$ because $S_F\subset B_1\cap B_2$ and $b_1=\pi,b_2=\pi^2$. Substitution $t=\pi u$ gives a map from $(W,J)$ to the diagram $B\to U$. Pull back relative cohomology on the algebraic diagrams using the cone description of Section~\ref{sec:setup}. In particular no extension of the graph coordinates across the annulus is needed.

\begin{lemma}\label{lem:wind}
This $W$ satisfies the hypothesis of Lemma~\ref{lem:annulus}. On absolute cohomology the component of the restriction of $w$ in
\[
              \mathcal H^n(B^o)(r)\otimes H^1(\G_m)(1)
\]
is $\cl(Y^o)\otimes[u]$, with $[u]$ the class of the coordinate.
\end{lemma}
\begin{proof}
Choose an affine chart of $S$ at a point of $Y^o$ with $h$ a unit and the $f_i$ normal coordinates. Shrink it so that $g=\pi^e g_1$ on $\V$ there and lift $g_1$ to a regular function $G_1$ on the ambient chart. Use the following extension of $F_u|_{\V}$ to that chart on the generic annulus.
\begin{equation}\label{eq:factor}
     \widehat F_u=\pi u h+\pi^e G_1
                  =\pi u h(1+\pi^{e-2}z G_1/h).
\end{equation}
Here the last factor is a unit on an open neighbourhood of the entire special chart times the special annulus, since $e>2$. The function $F_u$ itself could have zeros off $\V$ specializing to $Y^o$. At $W^o$ take a chart where $g$ is a unit and use
\begin{equation}\label{eq:other}
                      \widehat F_u=F_u=g(1+\pi u h/g).
\end{equation}
Again the correction factor is one on the special fibre. These units show that the closure of the removed generic locus misses the whole special fibre. Away from the special zero scheme one of the $f_i$ already gives this assertion.

Retain support on the common zero scheme of the $f_i$ in $W$ for the Gysin description of $w$. After restriction the annular coefficient with support lies in
\begin{equation*}
         \mathcal H^{2r}_{Y^o\amalg W^o}(B^o)(r)
                        \simeq \mathcal H^0(Y^o\amalg W^o)
\end{equation*}
by purity. Indeed the tube of the special complement misses the generic zero scheme. For this localization take the open of $S\times\mathcal A$ obtained by removing the closure of the excluded generic locus, and its further open deleting the zero scheme of the $f_i$. Their generic fibres are $W$ and its complement of the support, and their special fibres are products with the same special annulus. Restrict the localization cone using these models and take the product with the annulus on both terms. Away from $p$ use the nearby cycle complexes of Section~\ref{sec:comparison}. At $p$ the assertion concerns the quotient in Lemma~\ref{lem:annulus}, so we may make the whole supported calculation after de Rham comparison, with the cone formed on the de Rham complexes. The exterior product on the two terms commutes with restriction and induces the product on that cone. This argument needs only the absolute comparison for the original image of $w$. The displayed group allows the coefficient to be tested on a chart meeting each component before forgetting supports.

On such a generic chart, after inverting the final factor of~\eqref{eq:factor} or~\eqref{eq:other}, the supported class is the ordered cup product of the $r$ coordinate divisor classes with support, followed by $[\widehat F_u]$. This is the projection formula since $\widehat F_u$ agrees with $F_u$ on $\V$. Each coordinate divisor gives the corresponding special divisor class in the first factor. For $\ell\ne p$ use smooth base change in coordinates and the Kummer boundary on the punctured coordinate chart. At $p$ restriction of $d\log f_i$ to the tube of the special complement gives the rigid divisor class with support. The product is the special fundamental class with multiplicity one, by transversality~\cite[Propositions 2.8, 2.9, 6.6 and Lemma 7.1]{pet}.

It remains to take the coefficient of $[u]$ in the ambient unit. Away from $p$ the correction factors are integral units with zero branch symbol at the node, and a constant gives zero in geometric cohomology. At $p$ the logarithms of the final factors converge on sufficiently small strict neighbourhoods. Indeed the correction terms have norm strictly below one on the integral charts, and this inequality persists on shrinking a strict neighbourhood. Their logarithmic differentials are therefore exact. The factors $h$ and $g$ on their respective charts contribute only classes from the first factor. Thus~\eqref{eq:factor} contributes one and~\eqref{eq:other} contributes zero. Forgetting support gives $\cl(Y^o)$, compatibly with restriction of the cycle class from the proper special fibre in either theory.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Choose a local lift of the quotient vector of~\eqref{eq:extension}. Its image in absolute cohomology is $w$. By Lemma~\ref{lem:weight}, applying $N$ gives a vector in $j(P(X))$ independent of this choice. Pull back to $(W,J)$ and apply Lemma~\ref{lem:annulus}. The target of this restriction, with its twists, is a tensor product with the Kummer extension, by~\eqref{eq:localpair}. The image of the chosen lift in the quotient of this extension is $\cl(Y^o)$ by Lemma~\ref{lem:wind}. Hence its monodromy is
\[
                    v(\pi)\cl(Y^o)=(v(b_2)-v(b_1))\cl(Y^o).
\]
On the boundary this restriction is exactly difference on the common special open. It is injective on $j(P(X))$ by the last paragraph of Section~\ref{sec:kum}. This proves~\eqref{eq:main}.
\end{proof}

\section{Recovering all the Lefschetz components}\label{sec:lef}

There are two issues with using only the middle quotient. A middle cycle need not be given as a smooth subvariety. Also, projection onto the quotient loses the entire image of multiplication by a hyperplane class. We address the first issue on each auxiliary product separately.

\begin{lemma}\label{lem:smooth}
Let $M$ be smooth projective of dimension $2a$, $a>0$, over an algebraically closed field. Modulo multiples of a fixed very ample class to power $a$, the class in $\CH^a(M)_\Q$ of any cycle is a rational linear combination of smooth subvarieties of codimension $a$.
\end{lemma}
\begin{proof}
For an integral cycle $W$ take a resolution of $\OO_W$ by sums of negative twists of the fixed line bundle, stopping with a vector bundle $D$ as the last kernel. Such a resolution is obtained by successive global generation after twisting. The last kernel is locally free after sufficiently many steps by regularity. In the rational Chow ring the Chern character of $\OO_W$ vanishes below degree $a$ and its term in degree $a$ is $[W]$~\cite[Chapter 18]{fulton}. Consequently after any twist of $D$ its Chern character below degree $a$ is polynomial in the hyperplane class, and its degree-$a$ term is $\pm[W]$ modulo the $a$th power of that class. Newton's identities give the same assertion for $c_a$, with coefficient $\pm(a-1)!$.

We can add trivial summands to arrange rank $m\ge a+1$, then twist sufficiently far to separate first jets. For $m-a+1$ general sections the locus of rank at most $m-a$ has expected codimension $a$ or is empty. The next rank drop has expected codimension $2(a+1)$ and is absent. The locus is smooth. Indeed at a point in the rank-$m-a$ stratum, after fixing the values the first derivatives still vary freely. Failure of surjectivity onto the $a$-dimensional normal space has codimension $2a-a+1=a+1$ in the derivatives. Together with the $a$ conditions on values this exceeds $\dim M$. The degeneracy formula~\cite[Theorem 14.4]{fulton} gives $c_a$ of the resulting bundle. If the locus is empty, the quotient by these sections has rank $a-1$ and $c_a$ vanishes. The argument is valid in positive characteristic.
\end{proof}

For $X$ of dimension $d$ and $0<r\le d$ we give the simultaneous injections needed in the proof. Write $H^i=H^i(X)$ and suppress the twists temporarily. For each
\[
                 \max(0,2r-d)\le i\le r
\]
put
\begin{equation}\label{eq:aux}
 s_i=d-2r+2i,\qquad j_i=d-2r+i,\qquad a_i=d-r+i.
\end{equation}
These are nonnegative with $j_i\le s_i$ and $a_i>0$. The product $M_i=X\times\PP^{s_i}$ has dimension $2a_i$. Use the very ample class $l+u$ where $u$ is the hyperplane from projective space. Consider
\begin{equation}\label{eq:joint}
 H^{2r}(X)(r)\longrightarrow\bigoplus_i P(M_i),\qquad
           c\longmapsto \big([c\,u^{j_i}]\big)_i .
\end{equation}

\begin{lemma}\label{lem:inject}
The map~\eqref{eq:joint} is injective.
\end{lemma}
\begin{proof}
The quotient by $l+u$ in the projective bundle formula is substitution $u=-l$ with $l^{s_i+1}=0$. Thus the $i$th test is $(-l)^{j_i}c$ in degree $2a_i$ modulo $l^{s_i+1}$. In the Lefschetz decomposition write
\[
                     c=\sum_k l^k c_k,\qquad
                  c_k\in H^{2r-2k}_{\rm prim}.
\]
The possible $k$ are the indices in~\eqref{eq:aux}. In the string starting at $c_k$ the last power of $l$ is $s_k$. For $k<i$ we have $j_i+k>s_k$, so the term is zero. For $k>i$ we have $j_i+k>s_i$, so the term vanishes in the quotient. At $k=i$ we have $j_i+i=s_i$. The last term of that string survives injectively by hard Lefschetz and the direct sum decomposition. This proves the lemma on characteristic-zero cohomology, which suffices by comparison. One may also use hard Lefschetz directly on the special fibre.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:all}]
Apply Lemma~\ref{lem:smooth} to the cycles $c\,u^{j_i}$ on the special fibres of the $M_i$, with the indicated very ample classes. The unwanted powers disappear in the middle quotients. Theorem~\ref{th:main} recovers each projected class by a rational scalar and an inverse on the image of $j$. Now use Lemma~\ref{lem:inject}. All cycles and auxiliary generic equations in a finite list are defined after finite extensions. A further extension preserves the monodromy normalization using $p$. In codimension zero use the components directly.
\end{proof}

For example, for a surface and $r=1$ the tests use $X$ and $X\times\PP^2$. The first sees the primitive divisor class and the second the coefficient along $l$. Even when $X$ has only one available polarization it is not necessary to vary it to recover the lost coefficient.

\section{Rational local maps}\label{sec:input}

From here on the base is a number field with a chosen place at which we have a smooth projective model. All assertions using the arithmetic tensor curve are conditional. We have not independently verified that series. We use the following statements of Part II of article XXIX~\cite{xxix}. Fix one common choice of the simultaneous systems there, including the admissible tensor price, the embeddings and the comparison maps. We will specify when we need this at more than one place.

\begin{enumerate}
\item[(R)] Theorem 9.2 and Proposition 37.2 give the simultaneous category of rational systems. This includes the usual cohomologies of pairs with their actual comparisons, also for finite diagrams induced from number fields. The pure systems are semisimple and realization at any one coefficient prime gives full Hom after scalar extension.
\item[(M)] Theorem 43.1 gives rational local maps between systems over $\Q$, with the usual tensor operations. They include global maps, the individual Weil operators, the marked Artin coordinates and $N$ with its Tate input, with the normalization of that article. We include semisimplicity of the Weil actions as used there, from~\cite[Proposition 3.1]{xiii}. After extension of scalars these maps give precisely all maps respecting the labels of Frobenius eigenvalues modulo roots of unity. The Weil--Deligne intertwiners are a rational subspace. Over $k=\Qb$ there is a common local fibre $\omega$ realizing the maps at every coefficient prime.
\end{enumerate}

For precision, a rational local vector of $V$ is a member of $\Hom_p(\one,V)$ of~\cite[Theorem 43.1]{xxix}. Its realizations use the actual local comparisons there. It has Frobenius label one. For good reduction this means that some power of Frobenius fixes it. This rational structure on the space of vectors is important. The existence of some identifications of the scalar-extended spaces would not suffice.

\begin{proposition}\label{prop:rational}
Assume \textup{(R)} and \textup{(M)}. For every rational special cycle as in Theorem~\ref{th:atc} there is a rational local vector whose realization at every coefficient prime is the class of that cycle on the marked summand. The same holds for a finite list of such cycles in tensor constructions obtained by taking products and applying algebraic projectors.
\end{proposition}
\begin{proof}
Make the finite extension required in Theorem~\ref{th:all} and enlarge it to include a field of definition of all special cycles in the residue field. For data over $F$ work over $\Q$ by viewing the varieties as $\Q$-schemes. This induces the systems. In the local category isolate the given embedding by the corresponding point idempotent of the permutation algebra $H^0(\Spec F)$. These are rational local maps by the Artin marking in (M). Here we use the module description in~\cite[Section 42.4]{xxix} and the separate embedding coordinates in Theorem 43.1 there. Lemma 43.2 by itself only selects a place. The algebra acts on the induced cohomology. We therefore retain exactly the desired component of each map. The monodromy acts component by component, since it is zero on the Artin algebra and satisfies the tensor rule. The same reference pair at $p$ works on restriction to a subgroup. The local vector sought has all other components zero. If it is desired in the original system before the finite extension, use the trace on induced objects after making this selection. On a single component the finite base-change trace is the identity onto the indicated original component.

First apply the local operator in (M) to the \emph{cohomological} pair~\eqref{eq:kummer} at $(1,p)$, with exactly the quotient and subobject identifications of Section~\ref{sec:kum}. Its induced map on the two Tate lines is a nonzero element of $\End_p(\one(1))=\Q$. Indeed (M) gives a rational endomorphism and identifies its scalar extension with the full endomorphism space of the one-dimensional fibre. Divide the operator by this rational scalar. The normalization now agrees at every coefficient prime, without comparing signs for relative homology and cohomology.

Consider~\eqref{eq:extension}. The monodromy $N_E$ vanishes on $C(2)$ and has image in $C(1)$, with $N_E$ written from $E(1)$ to $E$. These are identities of rational local maps as they can be checked after extension of scalars. Thus $\partial E$ is rational. Here and in taking preimages one can proceed just by rational linear algebra. A factorization of a label-preserving map through a given injection, or out of a quotient on which it vanishes on the kernel, is a linear system on the rational local map spaces. Whenever the factorization exists on the actual vector spaces and is unique, it respects the labels, by their direct sum decomposition. By (M) the linear system then has a unique solution already over $\Q$. The same argument applies on an Artin summand.

The scalar in~\eqref{eq:main} is a nonzero rational number. Use the two injections $j$ and~\eqref{eq:joint}, and perform the remaining operations of Theorem~\ref{th:all}. Their common realization is exactly the specified class, by the simultaneous calculation, without choosing bases of special cycles. The statement for products follows by applying the construction to the product model and composing with the indicated maps.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:atc}(1)]
A finite list of vectors obtained by Proposition~\ref{prop:rational} has its rational span in a rational local map space. Scalar extension of this space injects into the space of vectors at each coefficient prime. Thus even the relation space after scalar extension is the scalar extension of the rational relation space. A correspondence, using the K\"unneth components and the dualities of the lifts, is a local map as well. Its rank is the rank of that map on the common fibre $\omega$, since base change gives the actual realizations. All these arguments apply after a common finite extension and hence to geometric special fibres.
\end{proof}

This result concerns varieties with the stated lifts. It does not supply a rational fibre functor for the whole cohomology ring over $\Q$. The common fibre for the maps in (M) is over $k$. In particular, rationality of a cycle in a local map space must be distinguished from a rational structure on each cohomology group compatible with all products.

\subsection{Numerical equivalence for mixed products}\label{sec:num}

The following application uses no linear or nonlinear period assertion. We use standard conjecture D in the form that numerical equivalence coincides with homological equivalence on rational cycles. For the argument at selected coefficient primes compare Clozel's method~\cite{clozel} in the motivic form of Milne~\cite[Theorems 0.2 and 4.3, Section 5]{tff}. The square result is needed for each factor separately. For abelian varieties alone a stronger conclusion follows from the proposed CM results of OpenAI, as explained by Milne~\cite[Theorems 2.1 and 3.1]{cmfinite}. Our argument for mixed products uses no CM Hodge assertion as an additional hypothesis.

\begin{corollary}\label{cor:num}
Assume \textup{(R)} and \textup{(M)} at the residue characteristic $p$ as in Theorem~\ref{th:atc}(1). Let $S$ over $\ol{\F}_p$ be any product of K3 surfaces, smooth projective curves and abelian varieties. Then standard conjecture D holds on $S$ in all degrees for every $\ell$-adic realization, including crystalline cohomology at $p$. The same holds for a smooth projective variety admitting a dominant generically finite morphism from such a product.
\end{corollary}

\begin{proof}
Work componentwise and first omit abelian varieties. The factors have smooth projective lifts over localizations of number fields after residue field extension. For K3 surfaces start with Deligne~\cite[Corollary 1.8]{lift}. For a curve in a sufficiently positive complete embedding the Euler sequence gives $H^1(T_{\PP^n}|_C)=0$, and the normal sequence gives $H^1(N_{C/\PP^n})=0$. This gives an embedded lift over Witt vectors. Indeed in a small extension local lifts exist by lifting regular equations, and the differences on overlaps give the obstruction in this first cohomology group tensored with the kernel. Compatible lifts give a point of the projective Hilbert scheme~\cite{hilb} over the complete ring.

Here is the passage to a number field in both cases. At the closed Hilbert point over a finite field take the local ring of a reduced horizontal irreducible component through it, which exists by the lift. In this local domain of dimension $h$, $p$ is nonzero and can be completed to a system of parameters by $h-1$ elements. A minimal prime of the ideal of these elements cannot contain $p$, by the height theorem. On the quotient $p$ is a parameter, so the quotient has dimension one. By the dimension formula over $\Z$ its fraction field is a number field. Normalize and take a place above the point. The universal family is smooth there by openness and properness. We can use one common extension for the finite list, with embeddings at $p$ inducing the given residue identifications.

Fix $\ell\ne p$. By Theorem~\ref{th:atc}(1) the rational span of all geometric algebraic classes in a given degree injects into cohomology even after extending coefficients to $\ol{\Q}_\ell$. In particular it has finite dimension over $\Q$. This follows by testing finite lists, without assuming a bound on the fields of definition of the cycles.

Use the algebraic K\"unneth projectors given by the two extreme degrees and their complement on each factor. The extreme slots, paired with their complementary ones, can be removed by restriction or integration and put back by inserting units or point classes. It is enough to check nondegeneracy on each remaining product of middle slots
\[
          V=\bigotimes_i H^{m_i}(S_i,\ol{\Q}_\ell),
                \qquad m_i=\dim S_i,\quad \sum_i m_i=2r .
\]
We suppress the total twist by $r$ and use ordinary, unnormalized Frobenii. Choose a common $\F_q$ of definition of the factors. Write $A\subset V$ for the span of projected geometric cycle classes. The individual Frobenius operators act on its rational form just described, since their graphs act on cycles and commute with projection. The support of $A$ in simultaneous eigenspaces is consequently stable under conjugation of the algebraic eigenvalues over $\Q$. To see this, compute the joint eigenspaces by linear equations in a rational basis of that form. This is the step using independence of relations.

Each Frobenius acts semisimply and the whole centralizer on each slot is supplied by algebraic correspondences after extension of coefficients. For K3 surfaces this follows from~\cite[Theorem 10.1 and Section 10]{iik}. For curves, use $H^1$ of the Jacobian and Tate's theorem~\cite[Sections 1--2]{tate}. The pullback by a based Abel map identifies $H^1$ with that of the curve, and the Poincar\'e divisor on the Jacobian times its dual, pulled back using the polarization and endomorphisms, realizes the corresponding pairings on the curve. Points for the Abel maps can be included in the finite base field. Genus zero contributes no middle slot.

On the joint eigenspace indexed by $(\lambda_i)$, the tensor product of the separate centralizers supplies the full matrix algebra. Thus its intersection with $A$ is either zero or the whole space. By purity~\cite{weil}, complex conjugation acts on the eigenvalues by
\[
                          (\lambda_i)\longmapsto(q^{m_i}/\lambda_i).
\]
The space indexed by the latter tuple is exactly the perfect partner under Poincar\'e duality. Both occur together in $A$. This proves nondegeneracy on $A$ and hence detection of homological classes by intersections with cycles. Numerical triviality now implies vanishing at every prime by Theorem~\ref{th:atc}(1). The converse follows from the cycle class pairing.

An abelian variety of positive dimension $g$ is dominated generically finitely by a product of $g$ curves. Indeed take a smooth connected complete intersection curve of ample divisors (the variety itself when $g=1$). Its translates generate the variety since the curve has positive intersection with every nonzero effective divisor, in particular with a pullback from any positive-dimensional abelian quotient. The successive sums of a translate through zero strictly increase in dimension until they fill the variety, since equality would give stability under the curve. The sum map works. Finally pullback under a dominant generically finite morphism of smooth projective varieties preserves numerical triviality by the projection formula and is injective on cohomology by the degree formula. This gives both remaining assertions.
\end{proof}

For the same products there is an unconditional version at a positive-density set of $\ell\ne p$. In the splitting field of the finitely many Frobenius polynomials choose primes with Frobenius conjugate to complex conjugation, by Chebotarev. That conjugation commutes with the whole Galois group by the displayed formula. The support of the algebraic subspace is already stable under the local coefficient Galois group, which now induces this conjugation. The same proof at that $\ell$ works for all repetitions simultaneously. This explains why a common rational form suffices to pass to all coefficient primes. Neither this argument nor Corollary~\ref{cor:num} proves that every Frobenius-invariant joint eigenspace occurs.

\section{Orbit dimensions and the filtration test}\label{sec:orbit}

For the period statement let $V$ contain the induced systems and the finite diagrams needed for the chosen tensor constructions. Include the Tate and Artin objects used to select the given summands. Write $D$ for the de Rham fibre and $G$ for the identity component over $k$ of the group of tensor automorphisms of $D$ on the category generated by $V$. Its image on the chosen summands is all that matters. It can be computed over an algebraically closed coefficient field as the corresponding image of connected algebraic Galois monodromy by (R). Indeed the Zariski closure of the image acts on the fibre and has the same subrepresentations on all tensor constructions by the realization equivalence. For a pure subcategory one can also use semisimplicity and equality of the Hom spaces on all these constructions.

\begin{theorem}\label{th:orbit}
Assume \textup{(R)}, \textup{(M)} and the comparison genericity of~\cite[Proposition 50.3]{xxix}. For a finite tuple $a$ of the local vectors in Proposition~\ref{prop:rational}, let $a_D$ be the tuple of crystalline classes in de Rham coordinates under Berthelot--Ogus. Then
\begin{equation}\label{eq:orbit}
                      \trdeg_k k(a_D)=\dim G-\dim G_{a_D}.
\end{equation}
The orbit is defined over $k$ and the tuple is generic on it. Connected groups and their stabilizers can equivalently be calculated on the local fibre.

In particular, for a smooth projective model and its powers, take $G_X$ to be the connected image on the graded cohomology of the chosen lift with the Tate line included. Let $T$ be the connected Frobenius torus and let $Z_{G_X}(T)$ be its centralizer. Let $P_p$ be the field over $k$ generated by the coordinates of all rational special cycle classes on all powers. Then
\begin{equation}\label{eq:bounds}
       \dim G_X-\dim Z_{G_X}(T)
          \ \le\ \trdeg_k P_p\ \le\ \dim G_X-\dim T .
\end{equation}
Here one can take the lift to have positive dimension. The lower bound is realized by a sufficiently divisible Frobenius graph. The upper bound is an equality if $T$ is maximal, or if all the geometric Frobenius-invariant spaces on powers, after finite extension and the appropriate twists, are spanned by algebraic cycles at one coefficient prime.
\end{theorem}
\begin{proof}
Over $k$ use the comparison torsor $\operatorname{Isom}^{\otimes}(\omega,D_k)$ of~\cite[Section 50]{xxix}. Its selected geometric component is a torsor under $G$. The $a$ are defined over $k$ in the local frame by Proposition~\ref{prop:rational}. They are fixed by the connected Weil group and by monodromy. In fact each is fixed by an open subgroup of Weil on the marked good summands, and monodromy is zero there. Thus both the torus rescaling and the monodromy translation permitted in~\cite[Proposition 50.3]{xxix} leave their transported values unchanged. The resulting generic comparison on the component sends $a$ to $a_D$. Choose a $k$-point of this component to identify the two tensor frames. The evaluation map on this component has image the orbit of $a_D$ and is defined over $k$, so its value is generic on that orbit. The marking on the Artin algebra makes this just the chosen de Rham coordinate list, up to algebraic changes of coordinates and zero entries on the other summands. Here we use the same good-model comparison as in~\cite[Section 50]{xxix}. The agreement of the period maps and the Berthelot--Ogus interpretation are given by~\cite[Theorem 1.2 and Lemma 2.5]{niz}. Here we use the syntomic and $h$-cohomological comparisons, as in~\cite[Section 50, the ramified example at 3]{xxix}. For the parallel compatibility in the Bhatt--Morrow--Scholze construction see~\cite[Proposition 11.5 and Corollary 11.6]{iik}. That construction is outside the scope of the cited uniqueness theorem~\cite[Remark 1.3]{niz}. This proves~\eqref{eq:orbit}.

For the bounds include $H^*(X)$ and its Tate line and take the connected image on the marked component. A sufficiently divisible power of local Frobenius acts on this component, belongs to the connected group and generates $T$ up to Zariski closure. Here we use the semisimplicity of the Weil operators in the local comparison statement of~\cite[Section 43]{xxix}. The graph of the corresponding endomorphism of the special fibre gives its action on cohomology up to passage to the transpose graph. Through the diagonal and Poincar\'e duality its stabilizer is the centralizer of this operator. The Tate line is already detected in the cohomology by a hyperplane class, and in any case its endomorphisms are scalars. All the special cycle classes are fixed by $T$. This proves~\eqref{eq:bounds} by taking finite tuples. If $T$ is maximal, its centralizer in a connected reductive group is $T$. In this case even the field $P_p$ is generated by the indicated graph. In the chosen algebraic frame every other cycle vector $b$ is fixed by $T$. On the graph orbit $G_X/T$ the map $gT\mapsto gb$ is defined over $k$. Its coordinates at the generic point belong to the field of the graph entries.

For the last assertion the $T$-invariant tensors in all words are generated linearly by the classes in question under the spanning hypothesis. Indeed duals are obtained by Poincar\'e duality, and the weight of a tensor fixed by $T$ forces the total degree to be twice the twist. Use K\"unneth to read the separate words on powers. The common stabilizer in $G_X$ of the invariant tensors is $T$ by tensor duality for a torus. A finite set suffices by noetherianity. The dimension calculation can be made at the one coefficient prime by (M), giving equality.
\end{proof}

One may equivalently work with a collection of varieties by taking all mixed products. In calculations only involving $H^2(1)$ of surfaces with no odd cohomology one can use the connected image on these weight-zero spaces. On the even cohomology with the twists by half the degrees the other summands in degrees zero and four are fixed.

\subsection{A rational special class in the Hodge filtration}

For this part we use the following linear assertion in place of comparison genericity.
\begin{itemize}
\item[(L)] For $a\in I_p(V)$, the rational Weil--Deligne invariants of a rational system over $\Q$, the rational annihilator of its actual period $a_D$ is the annihilator of $D(Y)$ for the smallest global subobject $Y$ carrying $a$~\cite[Lemma 50.1]{xxix}.
\end{itemize}

\begin{lemma}\label{lem:artin}
Assume \textup{(R)} and \textup{(M)} at all finite primes. A pure subobject $Y$ of a direct sum of the induced, weight-zero, twisted smooth projective cohomologies over $\Q$ is Artin if its Hodge structure is of type $(0,0)$.
\end{lemma}
\begin{proof}
We give the trace argument of~\cite[Proposition 2.5]{xvii} in this situation. At a rational prime $q$ outside a finite set the trace of geometric Frobenius on $Y$ belongs to $\End_q(\one)=\Q$ by (M) at $q$. At each coefficient prime $\ell\ne q$ this trace is integral by compactness of the Galois image. At $q$ the ambient representation is crystalline, hence so is its subrepresentation. Its only filtration jump is zero. Weak admissibility implies that the Newton slopes are all zero. Indeed a nonempty negative-slope part would violate the subobject inequality, and their total is zero. Hence the trace is integral also at $q$. The ambient purity gives complex absolute value at most $\dim Y$ for the trace. Only finitely many traces occur.

Fix a coefficient prime. Chebotarev density and continuity give the same finite set as a bound for traces on the whole Galois image. By (R) the representation is semisimple. The trace pairing on the span of its image is nondegenerate. After extending scalars this follows by decomposing the span as a product of full matrix algebras, each acting with positive multiplicity. Choose a basis among the image elements. Each image element is determined by its traces against that basis, so the image is finite.

Finally embed this finite representation in copies of a regular permutation representation. A nonzero complement in $Y$ to all rational Artin summands would still have nonzero Hom from a permutation system after scalar extension. This contradicts fullness in (R) and semisimplicity. Thus $Y$ is Artin.
\end{proof}

If one uses (M) only at the designated prime, the finite-image statement of~\cite[Proposition 2.5]{xvii} can be assumed separately in this lemma.

\begin{proof}[Proof of Theorem~\ref{th:atc}(3)]
Let $c$ be the given class. Twisting by $r$, the filtration condition is membership in $\Fil^0$. Enlarge the number field $F$ so that $c$ is represented by a cycle defined over the residue field of the chosen place $w$. Put $V=\operatorname{Ind}_{F/\Q}H^{2r}(X)(r)$. Proposition~\ref{prop:rational} gives its local vector on the chosen summand. It is invariant under the local Weil group at $w$. Sum its translates over the embeddings at $w$, placing one copy on each summand, and put zero at the other places. By (M), including rationality of the Weil operators, this gives a rational vector $a\in I_p(V)$. One may use Weil representatives for the finite coset set. The sum involves no averaging denominator.

We have $a_D\in\Fil^0D(V)\otimes\Q_p$. In fact the invariant period is defined over $\Q_p$ by the comparison on $I_p(V)$. Its components at the other places are zero. The projection of its $F_w$-component to the chosen embedding is the given comparison of $c$. Its image modulo $\Fil^0$ is zero by hypothesis. Faithful scalar extension from $F_w$ to $\C_p$ detects this vanishing. This argument uses the entire induced system and makes no assertion that Frobenius preserves the Hodge filtration.

Take the subobject $Y$ in (L). Every rational linear form annihilating $\Fil^0D(V)$ annihilates $a_D$, and hence $D(Y)$. Thus $D(Y)\subset\Fil^0D(V)$ and strictness gives $\Fil^0 D(Y)=D(Y)$. Since $Y$ has pure weight zero, Hodge symmetry gives only type $(0,0)$. By Lemma~\ref{lem:artin}, $Y$ is an Artin system.

On Artin objects (M) gives the usual rational marking. Thus $a$ on $Y$ is a rational vector in that marking. Over a finite extension trivializing both the finite action and the embedding algebra, restrict the arrow $Y\to V$ and project to the chosen component using the corresponding point idempotent~\cite[Section 42.4]{xxix}. This gives one rational simultaneous class with the claimed specializations. It is of type $(0,0)$ after twist at every embedding. The comparisons are injective, so two such classes with the same marked specialization agree. This also proves the assertion if a larger field was used during the construction, after putting both classes over a common field.
\end{proof}

\subsection{What follows from the comparison of special maps}\label{sec:previous}

We give a second argument to make precise the relation with article XXVIII. In this subsection assume the proposed results~\cite[Proposition 49.1, Theorem 49.5, Lemma 53.1 and Proposition 53.2]{xxviii} with the joint orbit statement at the beginning of Section 53 there. In particular the comparison uses a genericity assertion. This argument is independent of Theorems~\ref{th:main} and~\ref{th:all}, and will not be used to prove rationality in Proposition~\ref{prop:rational}.

\paragraph{Reduction to special maps.}
We spell out the good-reduction case of the Grassmannian method in the proof of~\cite[Theorem 53.7]{xxviii}. Enlarge the number field at the chosen place to define all the special data. Denote a special fibre over the enlarged residue field by a subscript $s$. Resolve the structure sheaf of each integral cycle on $\X_s$ by vector bundles. Its leading Chern character is the cycle in the rational Chow group, as in Lemma~\ref{lem:smooth}. Twisting a bundle $E$ by $\mathcal L_s^m$ for $m$ large presents the twist as the pullback of a universal quotient $Q$ by a map $f:\X_s\to G_s$ to a Grassmannian. Thus
\[
             \operatorname{ch}(E)=
                 f^*\operatorname{ch}(Q)\exp(-m c_1(\mathcal L_s)).
\]
Only finitely many such maps are needed, and the tensors on the targets and the hyperplane classes are algebraic comparison tensors.

For the affine source take the complement $Y$ of incidence in $\X\times(\PP^N)^\vee$ for a projective embedding. This is affine by the Segre embedding. The projection $\rho:Y\to\X$ is an affine-space bundle and the boundary is a smooth relative projective-space bundle. This is among the models of~\cite[Lemma 53.1]{xxviii}. As smooth affine target take $\nu:I\to G$ parametrizing splittings of the universal quotient. It is an affine-space bundle, and $I$ is the open and closed rank component in the affine scheme of idempotent matrices. On $Y_s$ the quotient splits by affineness, giving $g:Y_s\to I_s$ with $\nu_s g=f\rho_s$. Apply~\cite[Proposition 53.2]{xxviii} jointly to these $g$. Compose with $\nu^*$ and invert $\rho^*$ in cohomology. These operations and the Chern formulas preserve the orbit assertion by equivariance. Away from $p$ the result is the required pullback by functoriality of reduction and smooth proper base change.

\paragraph{The value at the residue prime.}
For clarity one can lift the idempotent of $g$ to the weak completion explicitly. Lift its entries to a matrix $A$ on $Y$, and put $D=A^2-A$. Use
\[
              A^\dagger=A+(2A-1)
                     \sum_{j\ge1}(-1)^j\frac{\binom{2j}j}{2}D^j .
\]
The coefficients are integral even at $2$. Write $D=\pi H$ with $H$ an integral matrix on the affine model. The degrees of the entries of $H^j$ in fixed generators grow at most linearly in $j$. The series converges on a strict neighbourhood of the tube. The identity $2A^\dagger-1=(2A-1)(1+4D)^{-1/2}$ gives idempotence, and reduction gives the indicated rank. We have a lift $g^\dagger$ on the germ. Use the independence in~\cite[Lemma 53.1]{xxviii}.

Let $\beta$ denote proper crystalline to de Rham comparison over the completion, and let $\operatorname{res}$ denote restriction to the germ. For $c\in H_{\dR}^*(G_\eta)$, where $\eta$ denotes the generic point, the identity being used is
\[
   \operatorname{res}_Y\rho_\eta^*
       \big(\beta_{\X} f_{\crys}^*\beta_G^{-1}c\big)
       =(g^\dagger)^*\operatorname{res}_I\nu_\eta^*c .
\]
Indeed $\rho_s^*f^*=g^*\nu_s^*$ in rigid cohomology. Compute the affine terms on the two smooth weak formal models, with the map on forms just constructed. These are the germ computations by~\cite[proof of Lemma 53.5]{xxviii}. On the two proper models the comparison is Berthelot--Ogus by the compatibilities of Section~\ref{sec:comparison}. This gives the identity. For Chern classes use~\cite[Corollary 5.29]{pet}, the splitting principle and~\cite[proof of Corollary 11.6]{iik}. Invert $\operatorname{res}_Y$ by~\cite[Lemma 53.1]{xxviii} and $\rho_\eta^*$ by homotopy invariance. Thus the value in the orbit statement is the actual Berthelot--Ogus value. There is no need here for an assertion about $p$-adic \'etale cohomology of the affine tubes.

\paragraph{Consequences.}
The geometric orbit in Betti space is defined over $\Q$. This is explicit in~\cite[Theorem 49.5]{xxviii} and is preserved in Proposition 53.2 there by rational equivariant constructions and unique solutions. Enlarging diagrams projects the connected groups surjectively by Proposition 49.1 there. Hence the connected image on the indicated summands is the one in Theorem~\ref{th:orbit}. The de Rham tuple is generic on the transported orbit, giving~\eqref{eq:orbit}. The kernel of a matrix whose columns are the classes in a single space is constant on the orbit, since the group acts trivially on the source. This constant point of a Grassmannian descends to $\Q$. All geometric realizations away from $p$ therefore have that relation space after scalar extension. Transport and the preceding comparison give it also in crystalline cohomology. Ranks of correspondences are constant under the two changes of frame on source and target. This recovers the independence assertions, hence also the input to the proof of Corollary~\ref{cor:num}.

Assume now also \textup{(R)} and the finite-image assertion of Lemma~\ref{lem:artin} for the induced systems. For a filtered class as in Theorem~\ref{th:atc}(3), let $W$ be the rational linear span of its orbit on the marked Betti summand, after twisting. The transported span lies in $\Fil^0$, since this linear condition over $k$ holds at the generic point. We explain the descent from this one summand.

Pass to a finite Galois extension $E/\Q$ containing the previous field, large enough that the Galois image on that summand has connected closure. Choose a rational projector onto $W$ equivariant for that connected group, by reductivity. In the induced diagram with the embedding algebra of $E$, the stabilizer of the chosen embedding acts through this group on that summand by~\cite[Proposition 49.1]{xxviii}. Transport the projector to each summand by a group element over $k$. The transport is independent of the choice by stabilizer invariance and is rational by uniqueness, since the Betti embedding idempotents are rational. The block sum is equivariant for the full group and hence a system projector by \textup{(R)}. Its de Rham image is filtered over $E$. Containment in $\Fil^0$ at one embedding implies containment over $E$ by faithful extension. Thus the induced image is of type $(0,0)$ by purity and Hodge symmetry. It is Artin. The connected group therefore fixes $W$ pointwise. The rational orbit is a single rational Betti point, giving the prescribed values at every prime away from $p$. Its Artin comparison is in the marked component by~\cite[Proposition 49.1]{xxviii}, so the de Rham value and hence the crystalline class also agree.

\paragraph{The remaining distinction.}
Outside this last situation a common orbit allows a change of frame at each coefficient prime. It does not by itself identify the tuple with one element of the specific rational local map space of~\cite[Theorem 43.1]{xxix}. Applying the kernel argument to the tuple together with a basis of that space would require a joint comparison including the basis. Likewise the arithmetic residue surjection~\cite[Theorem 4.3]{xiii} and the rational formula for residues of extensions~\cite[Corollary 43.5]{xxix} do not by themselves identify a specified geometric cycle with a rational residue. Proposition~\ref{prop:rational} obtains that identification by constructing the extension and its maps in characteristic zero. We will use this simultaneous placement when comparing two fields inside $\C_p$ in Theorem~\ref{th:lattice}.

\section{Variational Hodge and Tate}\label{sec:variational}

We continue to assume \textup{(R)}, \textup{(M)} at all finite primes, and \textup{(L)} at the place in question. Use the following convention for Tate over number fields. Classes fixed after a finite extension are to be spanned by classes of algebraic cycles after extending coefficients to $\Q_\ell$. Rational descent by trace then gives the assertion for the invariants over any specified finite extension. Write $\mathrm{VH}^r(\X)$ for the following class version of the $p$-adic variational Hodge conjecture~\cite[Conjecture 9.2]{mp}. The crystalline class of every rational codimension-$r$ special cycle which goes into $\Fil^r$ under Berthelot--Ogus is the specialization of the class of a rational algebraic cycle on the geometric generic fibre. The assertion depends only on the cohomology class on the special fibre.

Related deformation results address a different target. Bloch, Esnault and Kerz~\cite[Theorem 1.3]{bek} give a criterion for lifting in a limit of $K$-groups over Witt vectors with a dimension bound. See Antieau, Mathew, Morrow and Nikolaus~\cite[Theorem D]{ammn} for continuous $K$-theory of proper smooth schemes and Binda, Lundemo, Merici and Park~\cite[Theorem B]{blmp} for a semistable version. Our target is an algebraic cycle class on the generic fibre. For the computational use of the obstruction given by the filtration see Costa and Sert\"oz~\cite[Definition 2.8 and Proposition 2.15]{cs}.

\begin{corollary}\label{cor:vh}
For a number-field model as in Theorem~\ref{th:atc}, either rational Hodge in codimension $r$ or rational Tate in codimension $r$ at one coefficient prime on the generic fibre implies $\mathrm{VH}^r(\X)$. The lifting class can be represented by a rational cycle over a finite extension of the number field.

Suppose in addition that at one prime $\ell\ne p$ the classes fixed by powers of Frobenius on $H^{2r}(X_0,\Q_\ell)(r)$ are spanned by cycles. Then $\mathrm{VH}^r(\X)$ is equivalent to rational Tate on the generic fibre, and the latter holds at one coefficient prime if and only if it holds at every one.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{th:atc}(3). Under rational Hodge, the rational Betti vector is algebraic. It is represented over $\Qb$ by spreading a cycle and specializing on a connected parameter space, since its class on the constant variety is locally constant. Its other realizations agree by comparison. Under Tate, choose finitely many algebraic cycle classes spanning the given vector at one prime. In fixed Betti bases these vectors and the target are rational. The linear system therefore has a rational solution, giving all the other comparisons as well. Compatibility with specialization follows from cycle class comparison for good models~\cite{bo,iik},~\cite[Section 9.1]{mp}. When the special cycle is defined over the actual residue field, its de Rham image is defined over the completion at the given place. Normalized trace from a finite extension defining a lifting cycle then leaves this class unchanged. This proves the first assertion.

Conversely take a rational simultaneous class fixed after a finite extension. At the chosen special prime its image in the local fibre is fixed by a power of Frobenius. It is a rational local vector by (R), (M) and the Artin marking. The spanning hypothesis and Proposition~\ref{prop:rational} place it in the \emph{rational} span of the special cycles, by descent of a linear system on the local vector space. Its crystalline image is the same rational combination. This is a class in the required filtration, since the global class has Hodge type $(0,0)$ after twist. Under $\mathrm{VH}^r$ it is the specialization of an algebraic class. Even if one starts with a cycle over an algebraic closure of the completion, one can use a cycle over $\Qb$ with the same class by spreading out on a connected base~\cite[Section 9.1]{mp}. Injectivity of comparison identifies that algebraic class with the original vector. Finally (R) gives the span of all Tate classes at any one prime by rational simultaneous classes, by applying Hom from the unit after finite extension. This proves the converse. Independence of rational Tate on the generic fibre from the coefficient prime already follows from (R) alone. After each finite extension, compare the rational subspace of algebraic classes with the rational space of morphisms from the unit, then extend coefficients.
\end{proof}

The statement about a rational simultaneous class and a particular algebraic cycle should not be confused with the lifting of a prescribed element of a Chow group. For that distinction see~\cite[Conjecture 2.2 and Remark 2.3]{emer}. Nor is rationality in the local map space enough to conclude algebraicity of all its vectors. Such a conclusion on a special fibre would require a spanning theorem.

\begin{corollary}\label{cor:curves}
Consider a finite product of number-field K3 surfaces whose complex fibres belong to either of the two real quadratic period-curve families of~\cite[Theorems 1 and 15]{curves}, allowing the families to be mixed and allowing repetitions. Assume that Hodge theorem. At every common place of good smooth projective reduction, $\mathrm{VH}^r$ holds on the product for every $r$, with no additional condition on ramification, Picard jumps or the Frobenius spectra.
\end{corollary}
\begin{proof}
Use the rational Hodge statement on the characteristic-zero product in Corollary~\ref{cor:vh}. No finite-field Tate input is needed for this implication.
\end{proof}

The same implication works for a product for which rational Hodge or Tate has been established by another method. It does not extend from number-field points to all models over arbitrary $p$-adic fields by density. In particular (L) is a statement about systems over number fields.

\subsection{The archimedean implication}

We record a deduction that separates the global comparison from the local construction. This gives no priority claim for Mumford--Tate or absolute Hodge comparison. Compare the proposed results of Fu~\cite[Theorems A and B]{fu}, Goel~\cite[Theorem 1.1]{goelabs},~\cite[Theorems A and B]{goel},~\cite[Theorem 1.1]{goelint} and Barez~\cite[Theorem B]{barez} with their respective inputs. For a conditional implication from the dyadic Tate conjecture to the Hodge conjecture preserving codimension see Zhang and Yang~\cite[Theorem 1.1]{zy}. The following proof only concerns smooth projective cohomology over number fields.

\begin{proposition}\label{prop:infty}
Assume \textup{(R)}, \textup{(M)} at all finite primes and the archimedean assertion of~\cite[Lemma 50.1]{xxix}. For a smooth projective $X$ over a number field $F$, an embedding $\sigma:F\hookrightarrow\C$ and a compatible embedding of $\ol F$, Betti comparison identifies
\[
 \operatorname{Hdg}^r(X_\sigma,\Q)\otimes\Q_\ell
   =\bigcup_{[L:F]<\infty}
       H^{2r}_{\Et}(X_{\ol F},\Q_\ell(r))^{\Gal(\ol F/L)}.
\]
In particular rational Hodge and potential rational Tate are equivalent in that degree. The connected algebraic Galois group on any finite sum of such projective cohomologies in arbitrary degrees agrees with the Mumford--Tate group after extension to $\Q_\ell$.
\end{proposition}

\begin{proof}
Pass first to a totally imaginary finite extension $E$ of $F$ and fix the embedding extending $\sigma$. In the Betti fibre of $V=\operatorname{Ind}_{E/\Q}H^{2r}(X_E)(r)$ put a given rational Hodge vector $x$ on that component and zero elsewhere. Let $c_B$ be the action of complex conjugation, including the twist. Then $a=x+c_B x$ belongs to $I_\infty(V)=B(V)^{c_B=1}$ and has Hodge type $(0,0)$ by conjugation compatibility~\cite[Definition 9.1]{xxix}. The summands are distinct, so the projection of $a$ to the first one recovers $x$, regardless of the sign of conjugation at any original real embedding.

The period of $a$ belongs to $\Fil^0$ after scalar extension. The archimedean rational annihilator assertion puts the entire de Rham fibre of the smallest subobject carrying $a$ in this filtration step. As in the finite-place argument, strictness and Hodge symmetry give type $(0,0)$. By Lemma~\ref{lem:artin} this subobject is Artin. After a finite extension trivializing the Artin action and the embedding permutation, the projection onto our chosen summand is equivariant. Thus $x$ is fixed over that extension in every realization.

Conversely apply fullness in (R) to Hom from the unit over each $L$. The invariant space is the scalar extension of a rational Betti subspace of Hodge classes. This proves equality. Rationality of algebraic Betti classes and spreading out now give the equivalence as in Corollary~\ref{cor:vh}. For the group assertion apply the equality to all tensor words, using mixed products, K\"unneth and Poincar\'e duality. The words of nonzero pure weight have no invariants on either side, by the Hodge weight and Frobenius purity. The two connected groups are reductive by polarization and (R), and equality of their invariant tensors identifies them.
\end{proof}

With the additional finite-place assumptions of Corollary~\ref{cor:vh}, including special Tate there, all three assertions are consequently equivalent. The proof of Proposition~\ref{prop:infty} neither uses the annulus calculation nor produces algebraic representatives for the common space.

\section{One correspondence per K3 reduction}\label{sec:one}

In this section we do not assume any of the arithmetic tensor curve results unless explicitly stated. Consider a finite list of $b$ polarized K3 surfaces over number fields with smooth projective polarized models at the chosen place over $p$. Group the models in rows $\rho$ according to their polarized geometric special fibres $S_\rho$. Fix identifications within each row and a common finite residue field of definition. On primitive $H^2(1)$ use normalized linear Frobenius over this field, increasing its degree so that it fixes divisor classes and distinct eigenvalues stay distinct under all positive powers. In row $\rho$ let $s_\rho$ count the distinct nontorsion reciprocal pairs, irrespective of multiplicities. For crystalline cohomology at a finite level $\F_q$ we take the \emph{linear} iterate $\varphi^{[\F_q:\F_p]}$, with the indicated twist, as in~\cite[Section 1]{tff}. Geometric Tate refers to the span of vectors fixed by a positive power of linear Frobenius after extending coefficients, using the finite-level comparisons. Write $s_*=\sum_\rho s_\rho$. Choose one member $\alpha$ of each pair, retaining the row index even for repetitions across rows.

For all mixed products with arbitrary repetitions put $\mathcal P$ equal to the $k$-algebra generated by the Berthelot--Ogus coordinates of geometric special cycle classes in algebraic de Rham bases. The twist convention uses divisor classes in $H^2(1)$. The primitive projector is algebraic by the point, unit and polarization projectors. A special correspondence on primitive spaces therefore has a matrix of such coordinates, and its class on these components is recovered from the matrix by the algebraic cup forms. We call the matrix of the specified identification between two members of a row a transport. Transports are isometries satisfying the composition rule.

\begin{theorem}\label{th:one}
Choose one root and one spanning tree in each row. There is a rational codimension-two correspondence on the special square at each root with the following property. If the $s_*$ selected eigenvalues are jointly multiplicatively independent modulo roots of unity, the entries of the root matrices and the tree transports, in either orientation, generate $\mathcal P$ as a $k$-algebra. In particular
\begin{equation}\label{eq:upper}
                      \trdeg_k\operatorname{Frac}(\mathcal P)
                                  \le 210b-s_* .
\end{equation}
When the nontorsion spectrum is simple and the primitive divisor space is a line, ordinary normalized Frobenius itself works, even before the residue field enlargement if the stated conditions persist after powering.

With the same joint independence, equality holds in~\eqref{eq:upper} under the assumptions of Theorem~\ref{th:orbit} if the connected global group on the primitive spaces is the product of the $b$ special orthogonal groups.
\end{theorem}

Compare the invariant calculation in Milne~\cite[Theorems 0.1 and 5.4]{tff}, the square and neatness results of Ito, Ito and Koshikawa~\cite{iik,neat}, and the relation method of Li~\cite[Section 3]{li}. For the paired words and descent by intersection numbers compare in particular Baker~\cite[Lemmas 3.15--3.16 and Theorem 4.66]{bakk3}. His Theorem B, stated there as Theorem 4.66(B3), treats the independent case at odd $p$ for a single K3 surface with good reduction of finite height over an absolutely unramified base. It assumes his abelian comparison hypotheses, with the additional hypothesis (H) for multiplicity greater than one. Here we want the polynomial algebra from \emph{one} rational matrix at each root. We allow repeated eigenvalues, different lifts of one reduction and several reductions at the same prime.

\begin{proof}
Let $\mathcal A$ be the algebra of the indicated entries, with the root matrices to be chosen. All entries lie in $\mathcal P$. Inverses of transports are adjoints for forms over $k$. Thus it suffices to work at the roots, and we may also take adjoints of the root matrices.

\paragraph{The square.}
On a root write $D$ for the rational primitive divisor space and $W$ for its orthogonal complement in the primitive space after extension to $\C_p$. The form on $D$ is nondegenerate. The dimension $d$ of $D$ is odd, since the remaining spaces occur in opposite pairs. Write $W_\lambda$ for an eigenspace in $W$. There is a rational algebra $B$ of correspondences on $W$ with adjoint $*$ such that
\[
              B\otimes_\Q\C_p=\prod_\lambda\End(W_\lambda).
\]
Indeed this is the square theorem~\cite[Theorem 10.1 and Lemma 10.4]{iik},~\cite[Section 2]{neat}, applied after removing the divisors by the inverse intersection matrix. See also~\cite[Section 2]{lifting}. To recall the scalar issue, Frobenius is semisimple away from $p$, and the square classes there span its commutant. The trace form on this matrix algebra is nondegenerate. Thus a rational intersection matrix of the full rank remains of the same rank in crystalline cohomology. The fixed-space dimension there is at most the multiplicity of the eigenvalue one on the twisted square, the same as away from $p$ by~\cite{km}. This proves equality, identifies the rational square image by numerical equivalence and transfers the squarefree polynomial identity for Frobenius. Applying the divisor and primitive projectors gives the assertion. The same reasoning or the divisor theorem identifies the torsion eigenspaces with divisors. All these assertions are stable after the residue extension chosen above. In particular $B\otimes_\Q k$ is a product of split matrix algebras indexed by the same $\lambda$, with adjoint exchanging opposite factors.

\paragraph{A single matrix.}
On $D$ take a rational orthogonal basis $v_1,\ldots,v_d$ and the shift $Nv_i=v_{i+1}$, with $Nv_d=0$. Here $N$ denotes only this matrix. It is represented by products of divisors. On $W$ choose an invertible $L\in B$ generating $B$ together with $L^*$. For the existence, generation is an open rank condition on words of bounded length, for instance length at most $\dim_\Q B$. It suffices to exhibit a point over $k$ by density of the rational points of an affine space. In each opposite pair of blocks choose dual bases so that adjunction interchanges the blocks by transpose. Put a diagonal invertible matrix with distinct entries on one block and a matrix with every entry nonzero and simple nonzero spectrum on the other. Arrange disjoint spectra across all blocks. In this diagonal slice the conditions on the spectra and the entries of the second matrices are simultaneous nonempty open conditions. Spectral polynomials separate the blocks and yield the individual diagonal idempotents on the first one. Sandwiching the adjoint between them gives all matrix units there. Adjunction supplies the opposite block. In the simple-spectrum case one may take $L$ to be Frobenius on $W$. Omit this step for $W=0$.

Use $M=N\oplus L$ for the root correspondence. The projector to $D$ is a polynomial in $M$ over $k$ by the coprime minimal polynomials. On $D$ the operator $(N^*)^{d-1}N^{d-1}$ is a nonzero rational multiple of projection to $v_1$, and shifting gives all matrix units. For $d=1$ use the projector itself. It follows that $\mathcal A$ contains the entries of all matrices in
\[
                     \End_k(D_k)\times(B\otimes_\Q k).
\]
If $d=1$ and all nontorsion roots are simple, the spectral projectors of ordinary normalized Frobenius already give this conclusion. This includes the stated choice before enlargement since its power suffices.

\paragraph{Recovering individual divisor coordinates.}
Convert matrix units to tensors using the inverse form. We obtain $v_i\otimes v_j$ up to rational nonzero scalars. For each opposite pair we likewise obtain
\[
                   e_{\alpha,i}\otimes e_{\alpha^{-1},j}
                   \qquad(1\le i,j\le \dim W_\alpha)
\]
where the two bases are dual. Indeed take matrix units over $k$ in the first block, use a basis on its realized module in which they are the usual units and take the dual basis on the opposite module. The tensors have entries in $\mathcal A$ and are realized by $k$-linear combinations of special cycles. Individual nontorsion eigenvectors need have neither property.

In a de Rham orthonormal frame over $k$, contract a unit volume form with the twenty vectors consisting of all these opposite basis pairs with $i=j$, followed by $v_1,\ldots,v_{d-1}$ in pairs. Raise the remaining index. The coordinates lie in $\mathcal A$, since only paired tensors were used. The result is orthogonal to those twenty vectors, with squared norm their nonzero Gram determinant in $k$. It is a scalar multiple of $v_d$, whose squared norm also lies in $k^\times$. The scalar is in $k^\times$ since $k$ is algebraically closed. This recovers $v_d$ and by the matrix units all $v_i$. The argument uses a volume form in an algebraic de Rham basis, without any cycle representing a volume on the generic fibre.

\paragraph{Arbitrary products.}
Remove unit, polarization and point slots and transport the remaining primitive slots to the roots. A special cycle is fixed by a power of common Frobenius. Under the independence hypothesis the invariant basis words have equally many occurrences from opposite eigenspaces at each root. Each word is therefore a permutation of the displayed pairs and individual divisor vectors. So is its dual for the tensor pairing, up to factors in $k^\times$. These words have entries in $\mathcal A$ and the dual words are classes with $k$ coefficients. Pairing the original cycle with a dual word gives an intersection number in $k$. Consequently all coefficients are in $k$, proving $\mathcal P=\mathcal A$.

\paragraph{The dimension.}
In the chosen divisor basis and paired bases the forms and root matrices are defined over $k$, and one can propagate these frames by the tree identifications. Thus the tuple is on an orbit defined over $k$ under the $b$ orthogonal groups of dimension $210$ each. On the special orthogonal groups the stabilizer reduces along the trees to the centralizers of $M$ at the roots. Commuting with $M$ forces commuting with $M^*$ and hence with all the matrix units. On $W$ this allows one scalar per opposite pair with its inverse. On $D$ it allows only a sign, which must be positive since $d$ is odd and the total determinant is one. The stabilizer is a torus of dimension $s_*$. This proves the upper bound. Theorem~\ref{th:orbit} gives equality under the additional hypotheses.
\end{proof}

\subsection{The period fields when there are relations}\label{sec:lattice}

Keep the list, roots, matrices and orientations of the previous proof, dropping joint independence. Denote by $\mathcal A$ the $k$-algebra generated by the root and transport entries constructed there. Define the relation lattice
\[
             \Gamma=\{m\in\Z^{s_*}:\ \prod_j\alpha_j^{m_j}
                                       \text{ is a root of unity}\}.
\]
The index of a word is the list of differences of the numbers of occurrences from the two spaces of each pair. Divisors have index zero. At coefficient prime $\ell$ let $C_\ell\subset\Gamma$ consist of the indices occurring with a nonzero component in a geometric algebraic class on some mixed product. Project and transport slots as above, using a fixed embedding of $k$ into the algebraically closed coefficient field. Work with the linear Frobenius convention also for $\ell=p$. Li~\cite[Theorem 3.2]{li} gives the monoid argument and notes the issue with negation at split primes. For a quotient by the internal relation lattices under blockwise full Tate see Pineda Montoya~\cite[Theorem 3.10]{spm}. Here we retain the actual algebraic indices without assuming full Tate on any block.

For one K3 surface, Baker~\cite[Theorem 4.67(C2)--(C4), (C6)]{bakk3} already introduces the subgroup of weights occurring with both signs, characterizes spanning of the invariant tensors by equality with the relation group, and studies the phase of each weight. His dimension formula for the algebraic classes in (C3) uses a support condition and trivial phase. In Proposition~\ref{prop:indices} we work on mixed products at every prime and define the subgroup by intersection numbers. In Theorem~\ref{th:lattice} we use different period hypotheses to compare the embedded fields, retaining the integral index even when their transcendence degrees agree.

For $m\in\Gamma$ use the minimal word with $|m_j|$ copies of the space with the indicated sign and no other slots. Take one ordering of these slots. Its projector is algebraic with coefficients in $k$, using the separated spectral projectors from Frobenius. Only idempotence on realizations is needed, since the intersection numbers depend only on the action in cohomology. The empty word is the point. Define $\Lambda$ by requiring a nonzero intersection number between two special cycles with coefficients in $k$ projected respectively to this word and to the word with opposite choices in the same slots. No realization enters this definition. The condition concerns the degree of the intersection after projection.

\begin{proposition}\label{prop:indices}
Without period assumptions, $C_\ell$ is an additive monoid and
\begin{equation}\label{eq:sat}
   C_\ell\cap(-C_\ell)=\Lambda,\qquad
   C_\ell\cap\big(\Gamma\cap(\Lambda\otimes\Q)\big)=\Lambda .
\end{equation}
In particular $\Lambda$ is a coefficient-independent subgroup. On all mixed products geometric rational Tate at one prime is equivalent to $\Lambda=\Gamma$ and hence implies it at every prime. Standard conjecture D at $\ell$ on all these products is equivalent to $C_\ell=\Lambda$.

Thus D holds at every prime if $\rank\Lambda=\rank\Gamma$, even without first settling the index. It holds at a given prime if the decomposition group there in the common splitting field of the eigenvalues has no nonzero invariant vector in $(\Gamma/\Lambda)\otimes\Q$.
\end{proposition}

\begin{proof}
The separate matrix units on an ordered list of eigenspaces are algebraic over splitting coefficients by the square calculation. A nonzero component in the algebraic span therefore supplies the entire ordered tensor block. Delete opposite pairs by contraction after choosing dual vectors and insert any such pair by the square theorem. Remove and insert divisor slots in the same way. Thus occurrence depends only on the index, and products followed by contractions give addition, as in~\cite[Theorem 3.2]{li}.

If both signs occur, the two full opposite blocks pair perfectly. Hence some projected cycles with $k$ coefficients have nonzero intersection. Indeed they span after scalar extension, so vanishing of all these pairings would persist after extension. Conversely any such nonzero intersection survives in every realization. This proves the first identity in~\eqref{eq:sat} and the subgroup assertion. For the second, suppose $m\in C_\ell$ and $nm\in\Lambda$ for a positive integer $n$. Then $-m=(n-1)m+(-nm)$ belongs to $C_\ell$.

The geometric fixed spaces consist exactly of the blocks of index in $\Gamma$, proving the Tate assertion. Averaging over a finite residue extension gives the conclusion over a specified field of invariance as well. At $p$ average conjugates of cycles using the linear Frobenius over the smaller field on their classes. On the resulting linear fixed space the twisted semilinear Frobenius gives finite cyclic descent, as in~\cite[proof of Lemma 10.4]{iik}. For D, if the support is symmetric the pairing on the algebraic span is perfect by the same block calculation. Conversely, if D holds, the rational cycle image has a nondegenerate intersection pairing with that in complementary degree. This pairing has finite rank since it factors through cohomology. A rational basis detected by a nonsingular intersection matrix remains independent on extending scalars. Thus the scalar-extended algebraic span also has perfect pairing, forcing both signs whenever either occurs.

The full-rank consequence follows from~\eqref{eq:sat}. For the local criterion the splitting-field Galois group preserves $\Lambda$ by conjugating the projectors and intersection numbers. The decomposition group preserves $C_\ell$ by local coefficient conjugation. At $p$ let $q=p^f$ and work over $K_n=W(\F_{q^n})[1/p]$ at a level containing the cycles. On degree $2r$ put $\psi=p^{-r}\varphi$ for semilinear crystalline Frobenius with its twist. If the coefficient automorphism $\tau$ acts on $K_n$ by the $a$th power of Witt Frobenius, use
\[
                         v\otimes c\longmapsto\psi^a v\otimes\tau(c).
\]
The two actions agree on $K_n$. This bijection commutes with the individual linear Frobenii formed over $K_1$ and then extended linearly to $K_n$, by base change. It fixes the rational classes of the cycles defined at that level, since absolute Frobenius pullback multiplies codimension-$r$ cycles by $p^r$ before twisting. Compare~\cite[proof of Lemma 10.4]{iik}. Now sum the orbit of an occurring $m$. The sum belongs to $C_\ell$ and has zero image in the rational quotient by hypothesis, so belongs to $\Lambda$ by~\eqref{eq:sat}. Adding its negative to the sum of the other terms gives $-m\in C_\ell$.
\end{proof}

\newpage
\begin{theorem}\label{th:lattice}
If $C_p=\Lambda$, the algebra $\mathcal P$ is generated over $\mathcal A$ by the coordinates of finitely many additional special classes, one nonzero projected word for each member of a basis of $\Lambda$ and its negative. Here the projected classes may have coefficients in $k$. The hypothesis holds in the full-rank case of Proposition~\ref{prop:indices} and also under \textup{(R)} and \textup{(M)} at $p$, by Corollary~\ref{cor:num}.

Under \textup{(R)} and \textup{(M)} assume also the full comparison genericity of~\cite[Proposition 50.3]{xxix} and the product group hypothesis in Theorem~\ref{th:one}. Put $P_0=\operatorname{Frac}(\mathcal A)$ and $P_{\rm cyc}=\operatorname{Frac}(\mathcal P)$. Let $P_{\rm loc}$ be the field generated over $k$ by the comparison coordinates of \emph{all} rational local vectors of the same products in the same twisted degrees and marked components, using \textup{(M)}. There exist $s_*$ elements $z_j\in\C_p$ algebraically independent over $P_0$ such that, with $z^m=\prod_j z_j^{m_j}$,
\begin{equation}\label{eq:mono}
       P_{\rm cyc}=P_0(z^m:m\in\Lambda),\qquad
       P_{\rm loc}=P_0(z^m:m\in\Gamma).
\end{equation}
Consequently $\trdeg_k P_{\rm cyc}=210b-s_*+\rank\Lambda$. The field extension $P_{\rm loc}/P_{\rm cyc}$ has transcendence degree $\rank\Gamma-\rank\Lambda$, and in the equal-rank case degree $[\Gamma:\Lambda]$. More generally, for $\Lambda'=\Gamma\cap(\Lambda\otimes\Q)$, the relative algebraic closure of $P_{\rm cyc}$ in $P_{\rm loc}$ is $P_0(z^m:m\in\Lambda')$. It has degree $[\Lambda':\Lambda]$ over $P_{\rm cyc}$. Thus equality of the two fields in~\eqref{eq:mono} detects geometric Tate on all mixed products.
\end{theorem}

\begin{proof}
Suppose first only that $C_p=\Lambda$. Start with a nonzero projected special class for either sign of each basis member. Using the separate matrix units with coefficients in $k$, obtain all pure basis words for each of these blocks up to nonzero scalar multiples. The scalars need not be known. Tensoring and contracting gives nonzero multiples of all basis words of every occurring index, because each cancelled pair can be chosen with pairing one. The coordinates of these multiples lie in the algebra of the claimed generators. The operations on entries use only permutations, cup forms, matrix units and the available transports. The resulting vectors are special classes with $k$ coefficients.

Take also the multiples of the dual words built by using opposite indices. Pairing corresponding nonzero multiples gives nonzero intersection numbers in $k$. Dividing the dual multiples by those numbers gives a dual basis still made up of special classes over $k$. Pairing any special cycle against this dual basis recovers its coefficients in $k$. This proves the algebra assertion without a comparison genericity hypothesis.

For the rest of the proof use \textup{(R)} and \textup{(M)} and the additional hypotheses. Proposition~\ref{prop:rational} gives the algebraic span over $k$ in the common fibre. Its scalar extensions are the actual spans in the realizations. The projector argument in Proposition~\ref{prop:indices} identifies that $k$-span with the sum of the word spaces of index in $\Lambda$, since equality can be tested after extension.

For the field calculation take the product of the primitive orthogonal spaces with the chosen frames in the common fibre over $k$, using the dual bases of the square calculation. Enlarge the stage to include the markings, the Tate line and $K(p)$. Choose a single generic comparison point by the allowed rescaling and monodromy translation as in Theorem~\ref{th:orbit}. The special transports and root matrices are local tensors being evaluated, so they place no global constraint on the comparison torsor. It has the specified values on the rational local vectors, since these are fixed by the connected Weil torus and killed by monodromy. We use the tensor fibre of~\cite[Theorem 43.1]{xxix} with its comparison on all local maps. The marked K\"unneth factors are tensor constructions in this fibre. The extra diagrams in Proposition~\ref{prop:rational} certify individual local maps into these factors. The genericity choices can be made once for the entire category by~\cite[Proposition 50.3]{xxix}. After identifying frames over $k$ the point is generic on a translate of the product of the special orthogonal groups. The stabilizer on the source side of the root and edge tuple is the full product of the $s_*$ scalar tori computed above, whether or not Frobenius is dense in it. Thus $\trdeg_k P_0=210b-s_*$.

For each pair $j$ choose a nonzero coordinate $z_j$ of the image of the first basis vector in the chosen eigenspace at its root. On the comparison component the $z_j$ are rational functions transforming by the distinct coordinate characters of the source stabilizer under right translation. All root and edge entries are fixed. The Laurent monomials in these functions have distinct characters, hence are linearly independent over the invariant field. By generic evaluation the $z_j$ are algebraically independent over $P_0$.

These $z_j$ are auxiliary coordinates of the rescaled comparison. For $q=p^f$ the label on the chosen space is $[\alpha_j^{1/f}]$, independent of the choice of root modulo torsion. A character of the labels rescales $z_j$ by its value on that label. It fixes $z^m$ for every $m\in\Gamma$. Monodromy vanishes on the marked good summands. Thus the individual coordinates can depend on the choice while the monomials used in~\eqref{eq:mono} are unchanged.

Every image of a basis vector in the opposite space has entries in $z_j^{-1}P_0$, by using the paired tensors with the chosen coordinate. Using a nonzero coordinate on the opposite side gives entries in $z_j P_0$ on the first side. Divisor and transport entries lie in $P_0$. Each nonzero basis word of index $m$ therefore has coordinates in $z^m P_0$ with at least one nonzero coordinate. By the first part the algebraic span over $k$ consists exactly of the indicated word spaces for $\Lambda$. By (M) the full local span consists exactly of those for $\Gamma$, since the trivial label means invariance under a power of Frobenius. These observations prove both equalities in~\eqref{eq:mono}. A lattice basis gives algebraically independent Laurent monomials, and in the equal-rank case representatives of the cosets give a vector space basis of the larger field over the smaller one, by clearing denominators and separating exponents. Apply this to $\Lambda\subset\Lambda'$ and then extend a basis of the saturated subgroup $\Lambda'$ to one of $\Gamma$. The remaining extension is purely transcendental. This proves all assertions.
\end{proof}

Here $P_{\rm loc}$ uses a particular rational structure on the local maps. Allowing arbitrary $p$-adic coefficients for the invariant vectors would destroy the field test. Knowing $nm\in\Lambda$ for some nonzero integer $n$ does not by this argument put $m$ in $\Lambda$.

There is again an orbit route to the transcendence degree of $P_{\rm cyc}$ under the assumptions of Section~\ref{sec:previous} on special maps and the product group hypothesis. Independence of relations gives the input to Corollary~\ref{cor:num}, so the finite generation assertion applies. Adjoin the projected generators to the root and transport entries, taking algebraic linear combinations of the original rational tuples. Their stabilizer inside the scalar torus is the intersection of the kernels of the basis characters of $\Lambda$, of dimension $s_*-\rank\Lambda$. This gives the same dimension formula. Separate dimension calculations for two fields would leave open their relative position inside $\C_p$.

\subsection{Choosing the lifts}\label{sec:choice}

The product group in the last theorem can always be arranged if the lifts are free to vary. We include the specialization argument to explain the local requirement. It is a version of the Hilbert irreducibility method in the study of jumping loci~\cite[Sections 1.2 and 8.1]{mp}. For density of algebraic Hodge generic points in the complex topology in a general setting see Baldi, Binyamini and Urbanik~\cite[Theorem 1.3]{bbu}. Here we impose a prescribed neighbourhood at a finite place.

\begin{proposition}\label{prop:choice}
For any finite list of polarized K3 surfaces over $\ol{\F}_p$, with repetitions allowed, one can choose smooth projective lifts over a common number field at a common place such that the joint connected Galois group on primitive $H^2(1)$ is $\prod_{i=1}^b\mathrm{SO}_{21}$ over algebraically closed coefficients. We allow replacing the polarizations by positive powers. Starting from a tuple of polarized lifts over the integers of a common finite extension $K/\Q_p$, one can take the new embedded lifts arbitrarily close to them with completion $K$. If the initial lifts are over a number field with that completion, the new field can be taken to contain the original one.
\end{proposition}

\begin{proof}
Start with the polarized lifts in the proof of Corollary~\ref{cor:num}. This step uses only Deligne and the Hilbert scheme. The generic fibres are K3 surfaces. Indeed $H^1(\OO)=0$ by semicontinuity, and a trivializing section of the relative canonical bundle on the special fibre lifts by vanishing of its first cohomology there. The section is nowhere vanishing by properness. Embed by sufficiently high powers, using complete linear systems and a common exponent. The primitive spaces and the partition into rows are unchanged. Indeed a geometric K3 surface has torsion-free Picard group. A nontrivial torsion line bundle and its inverse would both have no sections by ampleness, contradicting Riemann--Roch and Serre duality. Take the product of the characteristic-zero Hilbert schemes at these points.

We recall the deformation calculation, as in~\cite[Chapter 5, proof of Proposition 3.1, and Chapter 6, Propositions 2.4 and 2.8]{huy}. On each complex surface $X$ the Euler sequence gives $H^1(T_{\PP^n}|_X)=H^2(\OO_X)$. The map from $H^1(T_X)$ is contraction with the hyperplane class and is onto by Serre duality. Since $H^2(T_X)=0$, the normal sequence gives $H^1(N_{X/\PP^n})=0$ and identifies the image of embedded deformations with the hyperplane annihilating the polarization in $H^1(T_X)$. Thus the Hilbert scheme is smooth there, and local Torelli gives an open set of polarized periods. Shrink to a smooth geometrically integral neighbourhood of the original point over the common number field $F$, carrying the family of tuples of K3 surfaces. The K3 condition is open here. In a smooth proper neighbourhood the first cohomology of the structure sheaf vanishes, the Euler characteristic is two and the evaluation map for the canonical bundle remains an isomorphism after shrinking. Denote this neighbourhood by $U$ and the original point by $x$.

The joint Hodge group at a very general complex point is the product of the special orthogonal groups. Indeed trivialize cohomology locally. The periods range over an open set of independent oriented positive two-planes in the real primitive spaces of signature $(2,19)$. The Hodge circle acts by simultaneous rotations in those planes. For a fixed proper rational algebraic subgroup of the product, containment of the circles is a closed real analytic condition. It has empty interior. Otherwise, differentiating the circles and varying one plane at a time puts the differences of its rotation generators in the Lie algebra of the subgroup, supported on that one factor. By real analytic continuation this holds on the whole component of the space of planes. The span of the differences is a nonzero adjoint-invariant subspace for the identity component of $\mathrm{SO}(2,19)$, hence the full simple Lie algebra. Doing this in every factor contradicts properness. There are countably many rational subgroups. By Baire we can also avoid all proper subvarieties defined over $F$, so this is an embedding of the function field of $U$ into $\C$. The primitive structures are twisted to weight zero, so these circles determine the Mumford--Tate group. By~\cite[Theorem 10.3 and Remark 10.4]{commelin} the connected group at the generic point is the required product.

Fix an odd coefficient prime $\ell\ne p$ and take a direct sum of stable integral lattices in the primitive spaces. By normality the generic Galois group surjects onto $\pi_1(U)$. Let $\Delta$ be the image of $\pi_1(U)$ on their sum. There is a finite congruence quotient of $\Delta$ such that every subgroup surjecting onto it already has the full connected algebraic group. Here is a direct proof. The span of the matrix logarithms of the elements congruent to $1$ modulo $\ell$ is contained in the Lie algebra of the Zariski closure. For each such element $h$ the curve $\exp(t\log h)$ for $t\in\Z_\ell$ lies in that closure by continuity from nonnegative integers. The span is invariant under $\Delta$, hence under its algebraic closure. It has nonzero projection to every simple factor, since each projection of this finite-index subgroup is infinite and the logarithm is injective there. Thus it is the full product Lie algebra. Choose finitely many elements whose logarithms give a basis. Linear independence persists on sufficiently small congruence neighbourhoods. Reduction modulo this common power of $\ell$ proves the assertion.

After shrinking $U$ as necessary, let $U'\to U$ be the connected finite \'etale Galois cover of that quotient. Choose an \'etale coordinate map from a neighbourhood of $x$ to $\A^m_F$, $m=\dim U$. Locally at the chosen place $w$ of $F$ it has an inverse branch on a ball about the image of $x$. Take a common dense open in the target over which both the coordinate map and the generically finite composite from $U'$ are finite \'etale, using the full preimages in the chosen neighbourhood and its cover. By Hilbert irreducibility we can find an $F$-point of this open inside the ball whose fibre in $U'$ is a single closed point. Indeed translate the coordinates by the centre and scale by a sufficiently high power of $p$. Apply integral Hilbert irreducibility~\cite[Theorem 1.2]{hit} to a primitive element for the composite extension of function fields, excluding the proper closed locus where this presentation or the covers fail. The finite \'etale fibre in $U$ is then a single closed point as well, and its residue field embeds in $F_w$ by the chosen branch. Its completion at this embedding is $F_w$ since it already contains $F$. The fibre above that closed point in $U'$ is connected. Its Galois action on the torsor therefore gives the full finite quotient. This proves the group assertion at $\ell$, and~\cite[Theorem 10.3]{commelin} gives it at the other coefficient primes.

Use a small enough ball that the embedded Hilbert points have the same reduction as $x$. They extend at the new place by projectivity, and their families are smooth by flatness and properness since the special fibres are smooth. The same argument works in any smaller neighbourhood.

Finally suppose only local polarized lifts over $\OO_K$ are given. Embed them as above. There is a number field dense in $K$. Indeed perturb the minimal polynomial of a primitive element over $\Q_p$ to one with rational coefficients. Hensel's lemma gives a root in $K$ arbitrarily close to the element. Its powers still form a basis over $\Q_p$ by openness of linear independence, so the field generated over $\Q$ by the root is dense. At the $K$-point of the product Hilbert scheme take an \'etale coordinate projection defined over this dense field, choosing a nonzero Jacobian minor by smoothness. In the local inverse branch, take a parameter over the dense field arbitrarily close to the original parameter. Its inverse is algebraic over that field by quasi-finiteness and lies in $K$. Its field of definition inside $K$ is thus a number field with completion $K$. Closeness preserves the special fibres as before. Applying the number-field argument to this tuple gives the last assertion. This approximation presupposes the local lifts when the completion is prescribed.
\end{proof}

In particular, under the period assumptions one can apply the field test~\eqref{eq:mono} to every finite list of geometric K3 reductions by choosing the lifts. The procedure does not by itself determine $\Lambda$.

\section{A calculation for a quartic pencil}\label{sec:pencil}

As an application of the orbit statement, consider the pencil of Zheng~\cite[(1.1)]{zheng}
\begin{equation}\label{eq:pencil}
          X_t:\quad -x^4+x^3y+y^3z+z^3w=(27/256)^7t w^4
                                       \quad\text{in }\PP^3 .
\end{equation}
Take the following set of rational parameters.
\begin{equation}\label{eq:list}
 \{-3,2,17\}\ \cup\
 \{1\pm q\mid q>17\text{ prime},\quad
                  1\pm q\equiv 2,17,32\pmod {35}\},
\end{equation}
where the congruence is tested separately for each sign. The plus sign with $q\equiv1\bmod35$ already gives an infinite set. All these members of~\eqref{eq:pencil} have the same reduction at $5$. At $7$ the residues are in $\{2,3,4\}$.

At $p=5$ or $7$ take distinct parameters $t_1,\ldots,t_b$ in~\eqref{eq:list}. Work on the primitive $H^2(1)$ of the quartics. If $t_i$ and $t_j$ have the same residue, transport the identity of the common special fibre from the $i$th to the $j$th de Rham space by crystalline comparison. Call the resulting matrix $A_{ji}$. Write $F_i$ for the matrix of normalized special Frobenius on the $i$th de Rham space. Use algebraic bases throughout. These matrices are obtained from special cycles on products by taking the indicated cohomology components. In the other direction the corresponding graph classes on these components are recovered from the matrices using the rational pairings.

\begin{theorem}\label{th:quart}
The $k$-algebra of special cycle periods on all mixed products is generated, unconditionally, by the transports on one spanning tree per residue and one Frobenius matrix per residue.

For the dimension statements assume \textup{(R)}, \textup{(M)} and the comparison genericity used in Theorem~\ref{th:orbit}. Choose any graph on the $b$ vertices with edges only between equal residues. Include the entries of $A_{ji}$ for each edge, in either orientation. At any chosen vertices include the entries of $F_i$. If the graph has $c$ connected components, counting isolated vertices, and $a$ components with a chosen Frobenius matrix, the transcendence degree over $k$ is
\begin{equation}\label{eq:count}
                              210(b-c)+200a .
\end{equation}
Write $s$ for the number of distinct residues in the list. The field of \emph{all} Andr\'e $p$-adic periods of special cycles on all mixed products of the surfaces, with repetitions, has transcendence degree $210b-10s$.
\end{theorem}

\begin{proof}
We give the arithmetic and group calculations. They use the Picard test of a1gaoshanlaiyige~\cite[Theorem 1 and Sections 2--3]{four}, the local data in that paper and the inertia argument of Zheng~\cite[Section 5]{zheng}. The four rows needed here suffice. Fix a single coefficient prime different from $5,7$ and all the auxiliary primes $q$ used for the finite list.

\paragraph{The connected group.}
The geometric Picard numbers are one by~\cite[Theorem 1]{four}. The primitive representations have dimension $21$. At $5$, residue $2$, only one Frobenius root after normalization is torsion, counted with multiplicity. The endomorphism field of the transcendental Hodge structure has odd degree dividing $21$, hence is totally real by Zarhin's theorem~\cite{zarhin}. For the field and the description of the Hodge group see also~\cite[Chapter 3, Theorems 3.7 and 3.9]{huy}. By the Mumford--Tate theorem for K3 surfaces and their products~\cite[Theorem 10.3 and Remark 10.4]{commelin}, a sufficiently divisible power of Frobenius preserves the nondegenerate summand for every embedding of this field and acts there with determinant one. Each summand is odd-dimensional and therefore contributes an eigenvalue one. This forces field degree one and connected group $\mathrm{SO}_{21}$.

The joint connected group on the list is the product. Indeed its Lie algebra is reductive, projects onto each simple factor and has zero centre. Any simple ideal accounting for two projections would link their standard representations by an isomorphism, since type $B_{10}$ has no diagram automorphism. The Hom space on the connected group would be a line stable under the whole Galois group. By the polarizations it gives an isomorphism up to a quadratic character, since a nonzero invariant form on an irreducible standard representation is unique up to scalar.

For $-3,2,17$ the traces of the square of normalized primitive Frobenius at $7$ are $0,1,-1$, respectively~\cite[Section 3]{four}. This excludes such a link. For any further pair take the prime $q$ of the later parameter, ordering the added parameters by increasing prime. At most one sign works for each $q$, already modulo five. Each earlier parameter is nonzero of absolute value strictly smaller than $q$, since consecutive odd primes differ by at least two. Its difference from one is also nonzero of absolute value below $q$. Thus it has good reduction at $q$, whereas the later one specializes to the node at $t=1$. In fact on $x=1$ the singular point at this parameter has coordinates
\[
           y=4/3,\qquad z=-3/16,\qquad w=-16384/729
\]
and Hessian determinant $3^9/2^{18}$ in these variables. For nonzero parameter the partial derivatives exclude $x=0$ and force these coordinates and $t=1$ at a singular point. The translated equation has constant term of valuation one at the later parameter. The model is regular at the node, so Picard--Lefschetz~\cite[Exp.~XV, Theorem 3.4]{sga} gives a reflection on primitive cohomology. Inertia is nonscalar there and trivial on the earlier member. Again a character twist is impossible. This proves the product assertion.

\paragraph{The special tori.}
Write the polynomial of normalized primitive Frobenius as
\[
              p\det(1-xF_i)=(1-\epsilon x)Q(x),
              \qquad Q(x)=x^{10}R(x+x^{-1}),\quad \epsilon=\pm1 .
\]
Use the four reciprocal polynomials from~\cite[Section 3]{four}. Table~\ref{tab:calc} gives factorization witnesses, checked by the accompanying program. The primes $u,v$ give factor degrees $(10)$ and $(1,9)$ on $R$. At $l$, let $M$ be the least common multiple of the factor degrees on $R$. The $M$th power of Frobenius at $l$ fixes the ten pairs and reverses exactly $j$ of them. The last column gives a signed trace at the common prime $61$. In every factorization used for a polynomial the degree is preserved and the factors are simple.

\begin{table}[htbp]
\centering
\caption{Four rows of the quartic pencil.}\label{tab:calc}
\begin{tabular}{rrrrrrr}
\toprule
$p$&residue&$u$&$v$&$l$&$j$&trace at $61$\\
\midrule
$5$&$2$&$79$&$19$&$11$&$4$&$0$\\
$7$&$2$&$43$&$17$&$3$&$4$&$0$\\
$7$&$3$&$29$&$43$&$19$&$8$&$-2$\\
$7$&$4$&$13$&$3$&$5$&$3$&$1$\\
\bottomrule
\end{tabular}
\end{table}

Consider the rational signed permutation module on the reciprocal pairs, with the sign reversed when a chosen root is inverted. The action on pairs is doubly transitive by the first two factorizations. The exhibited partial reversal in the kernel of that action, together with its conjugates, distinguishes all the coordinate characters of the kernel. Its simultaneous eigenspaces are the coordinate lines. Transitivity then proves irreducibility. The trace at a common prime is the number of linear factors on $Q$ minus the number on $R$. Hence the three modules at $7$ are pairwise nonisomorphic over a common splitting field, in the sense of representations of its Galois group.

Mapping each signed basis vector to the corresponding root modulo torsion in $k^\times\otimes_\Z\Q$ gives a nonzero equivariant map on each module, since the roots of $Q$ are nontorsion by~\cite[Sections 2--3]{four}. It is injective on the direct sum for distinct residues at the fixed prime. Thus the connected Frobenius closure on the list has dimension $10s$. Theorem~\ref{th:one} now proves the unconditional generation assertion. The centralizer of each Frobenius in $\mathrm{SO}_{21}$ equals this individual maximal torus, even for Frobenius of determinant $-1$. A power generates the torus up to Zariski closure, and Frobenius commutes with that power.

\paragraph{The stabilizer.}
Each edge identifies two orthogonal groups by conjugation. Along a cycle of the graph the identifications compose to the identity, and all the Frobenius matrices on one component agree under transport. Thus an unmarked component contributes $210$ stabilizer dimensions and a marked one contributes ten. Subtract from $210b$ and use Theorem~\ref{th:orbit} to get~\eqref{eq:count}. The indicated spanning trees with one marked vertex on each attain $210b-10s$. Their full stabilizer is the product of the maximal tori transported along the trees. It is connected of dimension $10s$, so it equals the connected Frobenius closure $T$ it contains.
\end{proof}

Under the same period assumptions, for $-3,2,17$ the individual Frobenius matrices together have transcendence degree $600$ at each prime. At $5$ two transports raise it to $620$. At $7$ all special cycle periods together still have degree $600$. At $5$ just the two transports, without the Frobenius matrices, have degree $420$. The calculation uses no determinant-cycle assertion on the generic quartics.

\subsection{Every smooth row at four primes}

One can use all twenty-eight rows of~\cite[Section 3]{four}, including those with extra divisor classes. Fix $p\in\{5,7,11,13\}$. At $p$ choose any nonempty set $I$ of residues in $\{2,\ldots,p-1\}$. At the other three primes prescribe the corresponding entries of
\[
                   (2\bmod 5,\ 2\bmod 7,\ 7\bmod 11,\ 3\bmod 13).
\]
For each chosen residue at $p$ take any positive finite number of parameters $t=1+q$, with $q>17$ distinct primes satisfying the four conditions on $t$. There are infinitely many choices by Dirichlet's theorem since all prescribed values of $q$ are units at the four primes. Let $b$ count the resulting parameters and $s_\rho$ count the nontorsion pairs in row $\rho$ at $p$.

\begin{corollary}\label{cor:allrows}
The entries of the tree transports and one correspondence per chosen row generate the algebra of all mixed special cycle periods at $p$. On each root take normalized Frobenius on the orthogonal complement of divisors and the shift of Theorem~\ref{th:one} on primitive divisors. The transcendence degree is at most
\[
                               210b-\sum_{\rho\in I}s_\rho .
\]
Under the assumptions of Theorem~\ref{th:orbit} this is an equality. For one parameter per smooth row the bounds in order of increasing $p$ are $606,1002,1807,2207$.
\end{corollary}
\begin{proof}
Joint independence and simplicity at the selected prime are~\cite[Lemma 17 and Table 1]{lifting}, using the polynomial data of~\cite{four}. The sums of the pair counts over all rows at the four primes are $24,48,83,103$. The three auxiliary residues give three distinct entries among the square classes $-1,-7,-129,-187$ in~\cite[Theorem 1]{four}. Thus each member has geometric Picard number one. At least one of the auxiliary primes is $5$ or $7$ with residue $2$, so the odd-dimensional argument of Theorem~\ref{th:quart} gives endomorphism field $\Q$. Its inertia argument applies in order of increasing $q$, proving that the connected global group is the full product. Apply Theorem~\ref{th:one}.
\end{proof}

This application concerns entries of special correspondences. Neither a Hodge conjecture for the quartics nor a Kuga--Satake correspondence on their generic fibres is needed.

\section{Further periods in the coefficient field}\label{sec:mix}

Fix the embedding at $p$. The ranks in the preceding examples can be kept while adjoining period fields. Compare Baker~\cite[Theorem A]{bakmix} for a non-CM elliptic curve with ordinary reduction at an odd prime. For the transcendence problem for CM factors themselves compare~\cite[Theorem 1]{bakcm}. Our argument uses the additional comparison genericity input of article XXIX.

For a system in \textup{(R)}, use its local fibre $\omega$ over $k$ and an algebraic de Rham basis. For a system over a number field use the induced system with the indicated marking. At a fixed algebraic branch $b$ with $\log p=b$, take the de Rham readings of vectors defined over $k$ and fixed by the connected Weil torus. We call these the readings at that branch. They need not be killed by monodromy. The class of systems with graded pieces sums of Tate twists of Artin systems will be called mixed Artin--Tate here. Let $M_p$ be generated over $k$ by the readings on all these systems, using all algebraic branches.

\begin{theorem}\label{th:mix}
Assume \textup{(R)}, \textup{(M)} and the full comparison genericity of~\cite[Proposition 50.3]{xxix}, including the slice for $K(p)$. The field of Andr\'e $p$-adic periods of algebraic cycles on the reductions of smooth projective number-field models is linearly disjoint over $k$ from $M_p$. Any number of models, including all their mixed products, can be used at the fixed embedding.

In Theorem~\ref{th:quart} one can enlarge $M_p$ to the field of readings on all systems whose connected group has no simple Lie algebra factor of type $B_{10}$ in its reductive quotient. In particular one can include the Andr\'e periods of all CM abelian varieties with good reduction at the chosen place, and retain~\eqref{eq:count} over the enlarged field.
\end{theorem}

\begin{proof}
It suffices to work on any finite list. Use a common tensor stage containing the pure systems, the auxiliary systems, and the Kummer system $K(p)$. We work on the slice of~\cite[Proposition 50.3]{xxix} in the selected geometric component, where the Weil-fixed lift on $K(p)$ maps to the distinguished filtered lift. This is the branch zero slice. The torus rescaling permitted there makes the comparison generic on this slice while leaving unchanged all the readings in question. The other algebraic branches need no extra comparison point. With the original operator $N_{\rm ATC}$ and de Rham Tate generator $d_T$ of~\cite[Lemma 50.2]{xxix}, the branch-change formula for the comparison $J$ is
\[
                   J_b=J\exp N_{\rm ATC}(-bJ_T^{-1}d_T).
\]
This gives regular functions of the same comparison on the mixed stage. Equivariance with the Tate input gives $(Jt)_b=J_b t$ for every element $t$ of the connected Weil torus. Thus the readings of fixed vectors do not change. The auxiliary stage includes $K(p)$ and the Tate line.

Use the connected group $H$ of the joint stage, mapping onto the connected images $G$ on the pure systems and $A$ on the auxiliary systems. The image $G'$ in $G$ of the kernel of $H\to A$ is normal. The action of this kernel preserves the slice and fixes the auxiliary readings. By the subdirect product description $G/G'$ is a quotient of $A$. Since $G$ is reductive, this common quotient is reductive. In the mixed Artin--Tate case it is a torus of dimension at most one. Indeed the action on the graded pieces factors through the Tate character on connected groups, and its kernel there is unipotent. The weight homotheties map onto the common torus when it is nontrivial. Indeed the common quotient is detected by the Tate action. On the pure stage, which includes the Tate line, the grading by weight gives a cocharacter acting on this line through a nonzero power. It fixes all the pure cycle vectors, whose twists give weight zero. Hence the stabilizer of the tuple surjects onto the common torus. Thus $G'$ acts transitively on the orbit of the pure tuple under $G$.

For the quartics use just the weight-zero primitive representations on the pure side. Their group is a product of groups of type $B_{10}$. Under the stated restriction on the auxiliary systems the common quotient has dimension zero, so $G'=G$. The restriction persists under taking the joint auxiliary stage, since its Lie algebra embeds as a subdirect product on the separate generators. A simple factor of the semisimple quotient must survive on some generator. For CM abelian varieties the connected image on $H^1$ is a torus, since the CM algebra commutes with the action after a finite extension and $H^1$ has rank one over it. All their cohomologies are obtained by exterior powers.

In both cases the closure of the joint evaluation image is the product of the closure of the pure orbit and the closure of the auxiliary image. In fact over each achieved auxiliary point the kernel just considered produces the entire pure orbit. The evaluated tuple is generic on this product by comparison genericity on the slice. Consequently multiplication of the two coordinate algebras in the period field is injective on their tensor product over $k$. Localization gives linear disjointness of the fields. Passing to the union gives the assertion.
\end{proof}

For clarity, in a mixed Tate system the usual numerical unipotent periods, with the convention of Chen~\cite[Section 2]{chen}, are readings of the kind used here. For a grade $\Q(j)$ use its unique lift of the corresponding Frobenius eigenvalue and twist back by $-j$. The lifted vector is then fixed by the connected Weil torus. In the marked fibre it is algebraic since it is obtained by eigenspace projection and inversion of the graded projection. The splitting given by the Hodge filtration in the de Rham fibre is algebraic. The coefficients of the change of splittings are therefore in $M_p$. This argument concerns systems with the indicated realizations in \textup{(R)} and does not assume a period injectivity theorem for mixed Tate motives. For example it applies to Kummer systems, giving the rational prime logarithms with $\log_p p=0$ by~\cite[Lemma 50.2]{xxix}. Allowing arbitrary transcendental choices of branch would invalidate the assertion, since the reading of $K(p)$ can then prescribe a period on the other side.

\paragraph{Verification and disclosure.}
The ancillary programs check the Lefschetz indices, the factorization witnesses in Table~\ref{tab:calc}, the traces for the three initial parameters, and the divisor shift identities, the counts of nontorsion pairs and examples of the simultaneous congruences for Corollary~\ref{cor:allrows}. These checks do not verify geometric comparison or the arithmetic tensor curve inputs. The text was generated primarily with OpenAI Codex. No human verification or understanding of the arguments is claimed.

\begingroup
\small\raggedright

\endgroup
\end{document}